\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=144mm,textheight=218mm,centering,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{ink}{RGB}{28,55,83}
\definecolor{sea}{RGB}{4,103,97}
\definecolor{ember}{RGB}{161,78,39}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=sea,citecolor=sea,
pdftitle={Sharp jet thresholds for very general homogeneous complete intersections},
pdfsubject={Generalized jet schemes, complete intersections and singularities},
pdfauthor={},pdfcreator={LaTeX}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.7em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\nn}{\mathfrak n}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\bbI}{\mathfrak b}

\newcommand{\spec}{\operatorname{Spec}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\mld}{\operatorname{mld}}

\newcommand{\edim}{\operatorname{edim}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Cont}{\operatorname{Cont}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18.2}{22}\selectfont\bfseries\color{ink}
Sharp jet thresholds for very general\\[3pt]
homogeneous complete intersections\par}
\medskip
David Ganz \textperiodcentered\ Sponsor
\end{center}
\begin{abstract}
Fix $r\ge 2$ and degrees $d_1,\ldots,d_c\ge 2$. For a very general
homogeneous complete intersection $X\subset\A^n$ of these degrees,
the sharp threshold for pure dimensionality of all $r$-fold iterated
jets is $n\ge\sum_i d_i^r$. At and above this threshold, jets over
every finite local algebra $A$ of embedding dimension at most $r$
are integral complete intersections of the expected dimension. The
vertex fibre has codimension $n-\sum_i\ell(A/\mm_A^{d_i})$.
The proof works in every characteristic.

A cyclic distribution of residues separates the coefficient
equations and balances the orders of their factors. It gives faithful
flatness on every power of the maximal ideal. With one fewer test
parameter we compute mixed contact dimensions, the minimal log
discrepancies along the vertex fibre and at the zero jet, and a
two-ideal log canonical region in characteristic zero. In positive
characteristic we prove strong $F$-regularity and obtain the same
region from exact splitting bounds at every Frobenius level.

The exact vertex calculation and the discrepancy formulas persist
under higher-degree perturbations at an isolated singularity.
A single open suffices for bounded test length. For all lengths we
give a simultaneous arithmetic specialization and sufficient
bounds for arbitrary smooth projective complete intersections.
\end{abstract}

\smallskip
{\small\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 14E18. Secondary 14B05, 14J70, 13A35, 14M10.\par}
\medskip
{\small\noindent\textbf{Provenance.} AI systems developed the proofs
and prepared the text under human direction. No human authorship is
claimed.\par}

\clearpage
\thispagestyle{plain}
\tableofcontents
\medskip

\section{Introduction}\label{sec:intro}

For the affine cone over a smooth projective hypersurface of
degree $d$, the ordinary jets have the expected dimension in
$n\ge d$ variables. At $n=d$ extra components can occur. For a
second iteration even the dimension bound requires $n\ge d^2$.
The question of how this cost grows under iteration is especially
interesting because a jet of a singular variety may itself have a
large, highly nonisolated singular locus.

Musta\c{t}\u{a} asked whether $n\ge d^r$ suffices for pure
dimensionality and irreducibility of all $r$-fold iterated jets,
first for isolated homogeneous hypersurface singularities and also
for general equations \cite[Question 5.10]{survey}. We prove the
very general assertion for every $r\ge2$. The method allows mixed
degrees and gives an exact formula for the cost of imposing a centre
at the singular point. It also applies to many equations defined
over number fields.

\subsection{The threshold}

Unless we specify a ground field, $k$ is algebraically closed of
arbitrary characteristic. All test algebras are commutative finite
local $k$-algebras with identity and residue field $k$. Write
\[
 \ell(A)=\dim_k A,\qquad
 \edim A=\dim_k(\mm_A/\mm_A^2),\qquad
 b_A(j)=\ell(A/\mm_A^j)\quad(j\ge 0).
\]
In particular $b_A(0)=0$. The generalized jet scheme $J_A(X)$
represents maps from $\spec A$ to $X$ in families. The residue
field gives an evaluation $\pi_A:J_A(X)\to X$. For the ordinary
$m$-jet scheme we use $J_m(X)$, with test algebra
$k[t]/(t^{m+1})$. These two notations agree through the
representing property.

Fix integers $n>c\ge1$, $r\ge2$, and $d_i\ge2$ for $1\le i\le c$.
Write
\begin{equation}\label{eq:parameters}
  N=\sum_{i=1}^c d_i^r,\qquad D=\max_i d_i,\qquad
  \mathcal P_n=\prod_{i=1}^c \Sym^{d_i}((k^n)^*) .
\end{equation}
For $f=(f_1,\ldots,f_c)\in\mathcal P_n$ let $X=V(f)\subset\A^n$.
We call $f$ very general for a conclusion if the conclusion holds
outside a countable union of proper closed subsets in coefficient
space. We construct these subsets over the prime field. This
convention yields a statement at the geometric generic point even
when there are no very general closed points over the original
field. All conclusions about a fixed coefficient tuple are geometric.

\begin{theorem}[Sharp threshold]\label{th:main}
Suppose $n\ge N$. For very general $f$, the projective complete
intersection is smooth and the following statements hold for every
$A$ with $\edim A\le r$. Put $L=\ell(A)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $J_A(X)$ is an integral complete intersection of dimension
$(n-c)L$.
\item Its singular locus, as a set, is the vertex fibre
$W_A=\pi_A^{-1}(0)$. The codimension is
\begin{equation}\label{eq:vertex}
 \codim_{J_A(X)} W_A=n-\sum_i b_A(d_i).
\end{equation}
In particular $J_A(X)$ is normal whenever this number is at least
two.
\item For every $e\ge0$ the polynomial map
\begin{equation}\label{eq:restricted}
 (\mm_A^e)^{\oplus n}\ \longrightarrow\
 \bigoplus_i \mm_A^{d_i e},\qquad x\longmapsto (f_i(x))_i
\end{equation}
is faithfully flat. Its scalar coordinates form a regular sequence,
and every fibre is a complete intersection of the expected
dimension.
\end{enumerate}
For each fixed bound on $L$ a single nonempty open works for these
statements.

If $n<N$, every homogeneous complete intersection of the given
degrees with nonempty smooth locus has $r$-fold iterated jets
which fail pure dimensionality.
\end{theorem}

The restriction to $\mm_A^e$ measures the order of the entire
input, including at test algebras with relations between different
degrees. The expected dimension in part (iii) is
\begin{equation}\label{eq:power}
 n\big(L-b_A(e)\big)-\sum_i\big(L-b_A(d_i e)\big).
\end{equation}
In particular the gap between the smooth-locus dimension and the
dimension of this order condition inside $J_A(X)$ is
$n b_A(e)-\sum_i b_A(d_i e)$. Requiring only irreducibility
would give no such equality.

\subsection{Two ideals on a generalized jet scheme}

Assume $n\ge N$, take $A$ of embedding dimension at most $r-1$
and write
\[
 Y=J_A(X),\qquad W=W_A,\qquad o=\text{the zero tuple in }Y.
\]
Let $\aaI$ be the ideal of $W$ defined by the residue coordinates
and let $\bbI$ be the maximal ideal of $o$. Define
\begin{align}
 P_A&=\sum_{i=1}^c\sum_{j=1}^{d_i} b_A(j),&
 \Delta_A&=n-P_A,\label{eq:deltas}\\
 H_A&=L\left(n-\sum_{i=1}^c d_i\right).
\end{align}
Both $\Delta_A$ and $H_A$ are positive, with $\Delta_A\le H_A$.
For $A=k$ the two ideals and the two numbers coincide.

\begin{theorem}[Two centres]\label{th:centres}
For very general $f$ the following assertions hold simultaneously
for all such $A$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In characteristic zero $Y$ has canonical and rational
singularities. For $s,t\ge0$ the pair
$(Y,\aaI^s\bbI^t)$ is log canonical precisely on
\begin{equation}\label{eq:region}
 s\le\Delta_A,\qquad s+t\le H_A .
\end{equation}
Throughout this region the minimal log discrepancies along $W$
and at $o$ are respectively
\[
 \min\{\Delta_A-s,H_A-s-t\},\qquad H_A-s-t.
\]
In particular $Y$ is terminal if $\Delta_A\ge 2$.
\item In characteristic $p>0$ the coordinate ring of $Y$ is strongly
$F$-regular. Put $R=\OO_{Y,o}$. For $q=p^\nu$, $\nu\ge1$, and
integers $a,b\ge0$, there exists $g\in\aaI^a\bbI^b R$ such that
the $R$-linear map sending $1$ to $F_*^\nu g$ in $F_*^\nu R$
splits if and only if
\[
  a\le(q-1)\Delta_A,\qquad a+b\le(q-1)H_A .
\]
\end{enumerate}
\end{theorem}

Thus the exact integer inequalities for finite Frobenius powers
recover the same polygon as the birational calculation. These are
theorems in their respective characteristics. Comparing the formulas
requires no assertion that a chosen characteristic-zero system has
all of its reductions in the good locus.

\subsection{Special coefficients and genericity}

The proof exhibits an integral tuple $f^\circ$ of sums of products
of distinct variables. It has especially simple jet equations even
though its projective zero locus can be singular. The tuple provides
a specialization for all lengths. In characteristic zero a smooth
projective complete intersection whose equations reduce to
$f^\circ$ at one discrete valuation satisfies
Theorems~\ref{th:main} and~\ref{th:centres} in their positive
ranges. Such rational systems are dense for simultaneous
approximation at finitely many places of $\QQ$
(Theorem~\ref{th:arithmetic}).

A different argument uses restriction to linear subspaces. Suppose
the characteristic is zero or greater than $D$ and put
\begin{equation}\label{eq:uniform}
 B=\sum_{i=1}^c \binom{N+d_i-2}{d_i-1}.
\end{equation}
For every smooth projective complete intersection of the prescribed
codimension, $n\ge B+c-1$ suffices for the positive statements of
both theorems. The argument proves dominance of simultaneous
restriction of forms and treats coincident degrees as well as
different ones. We give a separate sharp argument for one quadric
in all characteristics. For a system with all degrees equal to
$d$ in characteristic zero we also get irreducibility for every
smooth projective complete intersection once
$n\ge2^r c d^{r-1}(d-1)+c$, by a different argument in
Section~\ref{sec:cubes}.

For a fixed $r$ the very general theorem gives the optimal
variable count for simultaneous conclusions about all test
algebras of embedding dimension at most $r$. We do not establish
a single Zariski open for unbounded lengths, or the full assertion
for every isolated hypersurface in the range $d^r\le n<B$.

\subsection{The main construction}

For a monomial test algebra in $r$ variables we keep one variable
$u$ as an ordinary jet parameter. The other $r-1$ variables record
a multi-index $\alpha$. For each degree $d$ write
$\alpha=dv+s$ coordinatewise. Our polynomial of degree $d$ has
one product of $d$ distinct variables for every residue vector $s$,
accounting for the number $d^r$.

Rational offsets, determined separately for each of the $d$
factors, select a single product of columns of $u$-coefficients.
The residual units in all coordinates of $s$ are allotted
cyclically to the factors. This makes the selected indices as close
as possible in total degree. It also ensures that different
$\alpha$ use disjoint scalar variables. We can therefore count
the cost of vanishing of each product by an ordinary order
calculation. The cyclic choice makes this cost exact even after
an order constraint on the input.

The same construction with no $u$ gives squarefree monomials on
pairwise disjoint variables. Their product uses the smallest
possible number $P_A$ of residue coordinates. This is the source
of the sharp Frobenius calculation. For the discrepancy calculation
we instead let the order in $u$ depend convexly on the degree in
the other variables. Both calculations depend on the same
balancing identity.

\section{Prior work and comparisons}\label{sec:history}

\subsection{Ordinary and generalized jets}

We use the functorial treatment of jets in
\cite{Vojta,EM,survey}. Hasse--Schmidt derivations describe
ordinary jets in any characteristic. The broader context of
iterative algebraic structures is developed in \cite{MS}. Our
choice of parameter algebra is purely algebraic. It carries no
additional operations.

The ordinary jets of locally complete intersection varieties
detect birational singularities. Musta\c{t}\u{a}'s irreducibility
criterion \cite{canonical} relates rational singularities to all
ordinary jet schemes. Dimension criteria for pairs and the study
of contact loci are developed in \cite{pairs,ELM}. A basic model
is the cone calculation of Ein and Musta\c{t}\u{a}
\cite{EMhom}. In that calculation, the order in one variable can
be extracted from all coordinates at once. Already for two jet
parameters there are many incomparable monomials and no single
common power can play that role.

Questions about the passage from jet schemes to their base were
studied by Ishii \cite{Ishii}. Examples of several components for
jets of determinantal varieties occur in Yuen \cite{Yuen}.
For monomial schemes, Goward and Smith describe the reduced
components by coordinate subspaces \cite{GS}. We need the
particularly simple instance given by a product of distinct
variables. The work here is to arrange that instance for every
coefficient without sharing variables.

The necessary hypersurface inequality is
\cite[Proposition 5.8]{survey}. Its proof uses vanishing to high
order in a total-degree truncation. We use simultaneous orders
$d_i j$ and a rectangular algebra large enough to retain all the
required lower-degree monomials. This gives a direct witness among
the iterated ordinary jets. While the equivalences of
\cite[Proposition 5.4]{survey} make graded tests particularly
important, we will work with arbitrary local test algebras throughout.

\subsection{The two-iteration result and related thresholds}

Ishii, Sannai and Watanabe prove that for one hypersurface with
algebraically independent coefficients in characteristic zero and
$n\ge d^2$, all ordinary jet schemes have rational singularities
\cite[Theorem 1.2 and Corollary 3.3]{ISW}. This gives the
two-iteration irreducibility conclusion by \cite{canonical}.
They also prove a necessary bound from $F$-purity
\cite[Theorem 3.5]{ISW}. Their use of monomials surviving in a
quotient by Frobenius powers is closely related to our
Section~\ref{sec:trace}.

For $r=2$ and $c=1$ our rationality conclusion thus agrees with
theirs. The new features in the proofs below include the
simultaneous treatment of different degrees, arbitrary embedding
dimension, exact dimensions with prescribed orders, and the
splitting calculation at every prime and every level. For one
cubic with $r=2$, a stronger uniformity in the choice of the
smooth projective cubic is available in \cite{Cubic}, together
with the exact vertex dimension and minimal log discrepancy in
that case. The case of a split quadric and the use of parity
classes are related to the punctual estimates of \cite{Cactus}.
We give all the arguments used for our thresholds here.

To see the numerical distinction between the different statements,
for a single degree $d$ and $r=2$ the smallest vertex codimension
over tests of embedding dimension at most two is
$n-d(d+1)/2$. The threshold for simultaneous irreducibility is
$d^2$. A vertex estimate for tests with $\mm^d=0$ by itself
would see only the first number. The full threshold is detected by
very deep order conditions.

\subsection{Discrepancies and Frobenius}

Our discrepancy argument uses inversion of adjunction and the
formula for minimal log discrepancies in terms of contact loci
\cite{EMY,EMlci,EM}. For inversion of adjunction on log canonicity
see also Kawakita \cite{Kaw}. We use the equality for minimal
log discrepancies in the locally complete intersection case.
The language of log canonical threshold polytopes is developed in
\cite{LM}. Here the two ideals are on a generally singular space.
The inversion step passes to a smooth ambient affine space, keeping
the ideal of the complete intersection with its full codimension
as coefficient.

In characteristic $p$, the basic computation is the complete
intersection case of Fedder's criterion \cite{Fed}. Strong
$F$-regularity and its localization tests come from the theory of
tight closure and Frobenius splitting \cite{HH,Glass,MP}.
Takagi and Watanabe introduced $F$-pure thresholds of pairs
\cite{TW}. Related threshold questions for regular rings include
\cite{BMS,BMS2}, and several input ideals occur in the theory of
$F$-volumes \cite{BNR}. We state our result directly in terms of
splittings so rounding conventions for pairs do not affect it.

Squarefree initial ideals provide information about depth and
cohomology \cite{CV}. The distinction between squarefree
degeneration and Frobenius splitting is important
\cite{KV}. The proof below uses a concrete coefficient in a
complete intersection product. In particular it verifies survival
after changing the test algebra and after varying the original
forms. A monomial order for the special forms alone would not
justify either step.

\subsection{Restriction problems}

Dominance of restriction for one smooth hypersurface was studied
by Starr \cite{Starr}. In his projective notation, substituting
source dimension $N-1$ and ambient dimension $n-1$ into the bound
of \cite[Theorem 1.1]{Starr} gives
$n\ge\binom{N+d-2}{d-1}+N-2$. The differential argument below
requires $n\ge\binom{N+d-2}{d-1}$ for one equation. It proves
dominance directly on the affine space of equations. We make no
optimality assertion for dominance. The jet applications only need
that some restriction meets each specified nonempty open.
For related questions on linear spaces and variation of linear
sections see \cite{BR,PRT}. Universality and flatness of restriction
maps for high rank polynomial families have also been studied by
Kazhdan and Ziegler \cite{KZ}. Our numerical condition is obtained
from the gradient of the highest degree participating in a
linear relation.

\section{Finite algebras and scalar equations}\label{sec:finite}

\subsection{Coordinates for a mapping scheme}

For a finite dimensional $k$-vector space $E$ use the same letter
for the associated affine space when no confusion is likely. Its
coordinate ring is $\Sym(E^*)$. For any commutative $k$-algebra
$R$ the $R$-points of $J_A(X)$ are
\[
 \{x\in(A\otimes_k R)^{\oplus n}:f_i(x)=0\quad(1\le i\le c)\}.
\]
After choosing a basis of $A$, one gets $cL$ scalar equations in
$nL$ variables. The equations in the $i$th group are homogeneous
of degree $d_i$. Different bases only change coordinates by
linear isomorphisms on the source and invertible linear combinations
on the output. The construction commutes with field extension.

For two test algebras $A,A'$ their tensor product is local. Its
ideal $\mm_A\otimes A'+A\otimes\mm_{A'}$ is nilpotent with
residue field $k$. Associativity of tensor products gives a
canonical isomorphism
\begin{equation}\label{eq:iterate}
 J_{A'}(J_A(X))\simeq J_{A\otimes A'}(X).
\end{equation}
Thus the $r$-fold iterated ordinary jets correspond exactly to
the algebras
\[
 R_{\mathbf h}=k[t_1,\ldots,t_r]/(t_1^{h_1},\ldots,t_r^{h_r}),
 \qquad h_i\ge1 .
\]
Their lengths are $\prod h_i$, and their embedding dimensions can
drop if some $h_i=1$.

The general local case behaves similarly with one important
difference. Choosing at most $r$ generators of $\mm_A/\mm_A^2$
and lifting them gives a surjection
$k[t_1,\ldots,t_r]\to A$, with the remaining variables mapped to
zero. Indeed products of $j$ lifts span $\mm_A^j/\mm_A^{j+1}$
by Nakayama's lemma. Nilpotence then gives the assertion. Since
$\mm_A^L=0$, the map factors through the quotient by all monomials
of total degree $L$. Its kernel may have nonhomogeneous generators.

Put
\[
 h_A(j)=\dim_k\mm_A^j/\mm_A^{j+1}\quad(j\ge0).
\]
We will repeatedly use the two estimates
\begin{equation}\label{eq:estimate}
 h_A(j)\le\binom{j+r-1}{r-1},\qquad
 b_A(d)=\sum_{j=0}^{d-1}h_A(j)\le\binom{d+r-1}{r}.
\end{equation}
They follow by counting the monomials in the presentation. For
$r\ge2$ and $d\ge2$,
\begin{equation}\label{eq:box}
 \binom{d+r-1}{r}< d^r.
\end{equation}
In fact the multi-indices of total degree $<d$ lie in the box of
side $d$ and miss, for example, $(d-1,1,0,\ldots,0)$.

\subsection{Height and the complete intersection condition}

Let $E$ be an ideal in a finite algebra and let $U_i$ be vector
spaces containing the values $f_i(E^{\oplus n})$. We always take
$U_i=E^{d_i}$ or the image of this space under a specified quotient.
The ideal power denotes the span of products, even in characteristics
where the span of pure powers can be smaller. Let $g_1,\ldots,g_m$
be the scalar equations obtained by choosing bases of the $U_i$,
where $m=\sum_i\dim U_i$.

\begin{lemma}[Height test]\label{lem:height}
Suppose the common zero scheme of the $g_j$ has dimension at most
$\dim E^{\oplus n}-m$. Then its dimension equals this number,
the list is a regular sequence in any order, and the map to
$\bigoplus_i U_i$ defined by these polynomials is faithfully flat.
Every fibre is cut out by a regular sequence of length $m$.
\end{lemma}

\begin{proof}
The origin is a common zero. The height theorem gives the reverse
dimension inequality and shows that every component has the
expected dimension. In the polynomial source ring $S$ the list is
a partial system of parameters at the homogeneous maximal ideal.
As $S$ is Cohen--Macaulay it is a regular sequence there in
any order. The annihilator modules testing regularity are graded,
so any nonzero such module has support at the homogeneous maximal
ideal. This proves regularity in $S$. These are the usual
height and depth criteria of \cite{Eis,Mat,BH}.

For flatness, give the target coordinate ring $C=k[y_1,\ldots,y_m]$
the grading $\deg y_j=\deg g_j$. Lift a homogeneous $k$-basis of
$S/(g_1,\ldots,g_m)$ to $S$, with span $V$. Multiplication gives
a surjective graded $C$-module map
\[
  C\otimes_k V\longrightarrow S,\qquad y_j\longmapsto g_j.
\]
Indeed, after reduction modulo the sequence, the remaining terms
have coefficients of smaller degree. Successive multiplication by
the regular sequence shows
\[
 \operatorname{Hilb}_V(t)=\operatorname{Hilb}_S(t)
                      \prod_j(1-t^{\deg g_j}).
\]
Consequently the source and target have the same finite dimension
in every degree and the map is an isomorphism. Since $1$ survives
in the quotient, the free module has positive rank. A translated
coordinate system of the target is a regular sequence and remains
one after this faithfully flat extension. The argument works over
any field extension and includes the empty list.
\end{proof}

\begin{remark}\label{rem:quotient}
An arbitrary linear surjection on each $U_i$ preserves the
conclusion. Complete the dual coordinates of the smaller output
to bases of $U_i^*$, then use the initial portion of the resulting
regular sequence. The same applies if one first proves the theorem
in a larger algebra mapping onto the given one, provided the input
and output subspaces map onto the corresponding smaller ones.
Indeed, after the output projection the pullback equations on the
larger input are independent of a complementary set of variables.
Their codimension is unchanged on removing those variables.
\end{remark}

\subsection{Dimensions under specialization}

We will compare zero fibres cut out by homogeneous polynomials,
possibly of different degrees. For such a fibre in an affine space
of positive dimension, its dimension is one plus the dimension of
its projectivization if that is nonempty. If the projectivization
is empty its dimension is zero. Every irreducible component contains
the origin. For example, the connected group $\mathbb G_m$
acts trivially on the finite set of components, and taking the
closure of a scaling orbit gives zero.

\begin{lemma}[Comparison]\label{lem:compare}
For a family given by homogeneous equations of positive degrees
on a fixed vector space, the dimension of the common zero fibre
is upper semicontinuous in the parameter. In particular an upper
bound for its dimension at a specialization holds at a generization.
For a homogeneous zero scheme $Z$ and a vector subspace $T$,
\begin{equation}\label{eq:cut}
   \dim Z\le \dim(Z\cap T)+\codim T .
\end{equation}
\end{lemma}

\begin{proof}
Projectivize the equations in the fixed projective space. The morphism
to the parameter scheme is proper. Upper semicontinuity of fibre
dimension for a proper morphism \cite{Har,Stacks} gives the first
claim, including the locus where the projective fibre is empty.
The zero-dimensional vector space causes no exception. For
\eqref{eq:cut} take a component of maximum dimension. It meets $T$
at least at the origin. Cutting by linear equations drops dimension
there by at most their number.
\end{proof}

No flatness of the equation family is required for this comparison.
Projectivizing is useful because a family of arbitrary affine
equations can lose a whole component at infinity. We will always
compare homogeneous systems before deducing conclusions for the
other fibres by Lemma~\ref{lem:height}.

\section{Monomial test algebras}\label{sec:monomial}

Here we describe a simultaneous reduction which preserves the
dimensions of all powers of the maximal ideal. Preservation of
length alone would not suffice for \eqref{eq:power}.

\begin{lemma}[Filtered specialization]\label{lem:monomial}
For $A$ of embedding dimension at most $r$ there is a family
of algebra structures on a fixed vector space, polynomial in
a parameter $\tau$, which is isomorphic to $A$ for $\tau\ne0$
and at zero is of the form
\[
 A_\Lambda=k[t_1,\ldots,t_r]/(t^\gamma:\gamma\notin\Lambda).
\]
Here $\Lambda$ is a finite down-set in $\NN^r$, where
$\NN=\{0,1,\ldots\}$. In a fixed basis throughout the family,
$\mm^e$ is spanned by the indices of degree at least $e$, for
every $e$. Hence $h_A(j)$ counts the indices of $\Lambda$ of
degree $j$.
\end{lemma}

\begin{proof}
Use the presentation by the degree-$<L$ truncated polynomial
algebra above. Choose positive integral variable weights $w_i$
such that the weights $w\cdot\gamma$ of monomials of degree
below $L$ are distinct and strictly increase with total degree
between degree levels. One may take
$w_i=M+(L+1)^{i-1}$ with $M$ larger than the sum of all possible
perturbations in those degrees.

Order the monomials from largest to smallest weight and retain
one if its image is linearly independent of the preceding images.
Every discarded monomial is thus a linear combination of retained
monomials of strictly greater weight. Multiplying such a relation
by another monomial shows that all multiples are discarded as
well, with the degree-$\ge L$ terms interpreted as zero. Therefore
the retained indices form a down-set $\Lambda$. The degree
preference shows that its elements of degree at least $e$ span
$\mm_A^e$ and form a basis of it.

Write $a_\gamma$ for the image of $t^\gamma$ when
$\gamma\in\Lambda$. In a product $a_\alpha a_\beta$, the
coefficient at $a_\gamma$ can be nonzero only if
$w\cdot\gamma\ge w\cdot(\alpha+\beta)$. Equality is possible
only for the retained index $\gamma=\alpha+\beta$. Multiply this
coefficient by
\[
  \tau^{w\cdot\gamma-w\cdot\alpha-w\cdot\beta}.
\]
For $\tau\ne0$ the resulting multiplication is the old one in the
basis $\tau^{-w\cdot\gamma}a_\gamma$. The associativity and unit
identities hold also at zero, where multiplication is addition of
indices if the sum is retained and zero otherwise. This is exactly
$A_\Lambda$. The power subspaces are the claimed coordinate spaces
both at zero and away from zero.
\end{proof}

In this proof a down-set means that $\alpha\le\beta$ coordinatewise
and $\beta\in\Lambda$ imply $\alpha\in\Lambda$. Such a set of
size $L$ lies in degrees at most $L-1$. There are therefore only
finitely many for each $L$. The lemma is a weight version of a
standard monomial degeneration \cite{Eis,Stu}. The explicit
direction of the substitution matters here. For instance, a
product which lies in a strictly higher power of the maximal
ideal must disappear in the homogeneous limit.

\begin{example}\label{ex:nonhom}
The algebra
\[
 A=k[z,u]/(zu,z^2-u^3,u^4)
\]
has basis $1,z,u,u^2,u^3$. Its maximal ideal has successive
dimensions $4,2,1,0$. A degree-compatible degeneration as above
sends $z^2$ to zero and retains $u^3$. The relation $z^2=u^3$
illustrates why simply choosing any monomial basis and assigning
degrees to its representatives would not give an intrinsically
correct count.
\end{example}

\begin{corollary}\label{cor:reduction}
For fixed forms it suffices to prove the height assertion in
Lemma~\ref{lem:height} for \eqref{eq:restricted} on all monomial
test algebras of embedding dimension at most $r$. For fixed
length bound this amounts to finitely many open conditions in
the coefficients of the forms.
\end{corollary}

\begin{proof}
The input and output subspaces in Lemma~\ref{lem:monomial} are
constant, and the polynomials of the map have coefficients
polynomial in $\tau$. The dimension comparison applies to their
zero fibres. For each down-set only $0\le e<L$ matters, and for
a fixed down-set and exponent the comparison applies again to
the family of forms.
\end{proof}

\section{Separating the coefficient equations}\label{sec:cyclic}

This section gives the construction for one degree $d\ge2$.
Write $m=r-1$. We distinguish the variable $u$ in a monomial
test algebra, and denote the other variables by $z_1,\ldots,z_m$.
The basis is
\[
  z^\alpha u^b,\qquad \alpha\in\NN^m,\quad 0\le b<h_\alpha .
\]
The heights $h_\alpha$ have finite support, are weakly decreasing
in the coordinate order, and satisfy $\sum_\alpha h_\alpha=L$.
An element is a list of columns
$\sum_\alpha z^\alpha x_\alpha(u)$ with
$\deg x_\alpha<h_\alpha$. Missing columns are zero. For a product
at $z^\alpha$, every contributing index is at most $\alpha$, so
all participating columns can be truncated to $h_\alpha$ when
that coefficient is computed.

\subsection{A distribution of residual units}

Let $s\in\{0,\ldots,d-1\}^m$. Number $d$ positions cyclically
from $1$ to $d$, beginning at $1$. Assign $s_1$ successive positions
to row $1$, then the next $s_2$ to row $2$, and so on, continuing
around the cycle without restarting. Denote the column vectors of
the resulting zero-one matrix by
$\epsilon_{s,1},\ldots,\epsilon_{s,d}\in\{0,1\}^m$. No position
is repeated within one row since each $s_i<d$. Two observations
will be used repeatedly,
\begin{equation}\label{eq:cyclic}
 \sum_{j=1}^d\epsilon_{s,j}=s,\qquad
 \abs{\epsilon_{s,j}}\in
 \{\lfloor\abs s/d\rfloor,\lceil\abs s/d\rceil\}.
\end{equation}
Here and below $\abs{\alpha}=\sum_i\alpha_i$ for nonnegative
multi-indices. The second observation follows by counting full
turns and the final incomplete turn.

For any $\alpha\in\NN^m$ write $\alpha=dv+s$ and set
\begin{equation}\label{eq:indices}
 \beta_j=v+\epsilon_{s,j}\qquad(1\le j\le d).
\end{equation}
Then $\sum_j\beta_j=\alpha$, each $\beta_j\le\alpha$, and the
integers $\abs{\beta_j}$ differ by at most one. In particular, with
$y_+=\max(y,0)$, for every integer $e\ge0$,
\begin{equation}\label{eq:balanced}
 \sum_j(e-\abs{\beta_j})_+=(de-\abs\alpha)_+ .
\end{equation}
Indeed if their average is below $e$, all are at most $e$, and
if it is above $e$, all are at least $e$. Equality of the average
to $e$ makes them all equal.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.93cm,y=0.72cm]
\foreach \j in {1,2,3,4,5}{
 \node at (\j,0.9) {$\j$};
 \foreach \i in {1,2,3,4}{
  \draw[gray!60] (\j-0.45,-\i+0.45) rectangle (\j+0.45,-\i+1.35);
 }
}
\foreach \i/\s in {1/3,2/4,3/1,4/4}{
 \node[anchor=east] at (0.23,-\i+0.9) {$s_{\i}=\s$};
}
\foreach \j/\i in {1/1,2/1,3/1,4/2,5/2,1/2,2/2,3/3,4/4,5/4,1/4,2/4}{
 \fill[sea!82] (\j-0.39,-\i+0.51) rectangle (\j+0.39,-\i+1.29);
 \node[white] at (\j,-\i+0.9) {$1$};
}
\foreach \j/\m in {1/3,2/3,3/2,4/2,5/2}{
 \node[ink] at (\j,-4.1) {$\m$};
}
\node[anchor=east] at (0.23,-4.1) {total};
\node[anchor=west,text width=42mm,align=left] at (6,-1.6)
{\small The first row ends at $3$. The second continues at $4$ and
ends at $2$. The twelve units make two full circuits and two
further steps.};
\end{tikzpicture}
\caption{Distribution for $d=5$ and $s=(3,4,1,4)$. The column
totals are the degrees of the five corrections in
\eqref{eq:indices}.}
\label{fig:cycle}
\end{figure}

\subsection{The special form}

Use $d^m$ disjoint groups of $d$ variables, with names indexed by
the residues and the cyclic positions. The form is
\begin{equation}\label{eq:special}
 f_d^\circ=\sum_{s\in\{0,\ldots,d-1\}^m}
                         \prod_{j=1}^d X_{s,j}.
\end{equation}
In all there are $d^{m+1}=d^r$ variables. Their columns are
$X_{s,j,\beta}(u)$. Put
\[
 o_{s,j}=\epsilon_{s,j}-s/d\in\QQ^m,\qquad
 w(s,j,\beta)=d^2\|\beta-o_{s,j}\|_2^2 .
\]
Each coefficient of a column has the same nonnegative integer
weight. The vectors and the norm here are used to index powers
of a degeneration parameter. No division by $d$ in the ground
field occurs.

\begin{lemma}[Selected products]\label{lem:separate}
After multiplying each input coefficient by $\tau$ to its weight,
the $z^\alpha$-column of $f_d^\circ$, divided by
$\tau^{d\|\alpha\|_2^2}$, has polynomial coefficients in $\tau$.
Its value at zero is
\begin{equation}\label{eq:selected}
  \prod_{j=1}^d X_{s,j,\beta_j}(u)
                     \pmod {u^{h_\alpha}},
 \qquad \alpha=dv+s ,
\end{equation}
with $\beta_j$ as in \eqref{eq:indices}. Products selected for
different $\alpha$ involve disjoint sets of scalar variables.
\end{lemma}

\begin{proof}
A term in the column from block $s'$ uses indices $\gamma_j$
summing to $\alpha$. As $\sum_j o_{s',j}=0$,
\begin{align*}
 \sum_j w(s',j,\gamma_j)-d\|\alpha\|_2^2
  &= d^2\sum_j \|\gamma_j-o_{s',j}-\alpha/d\|_2^2\\
  &\ge 0 .
\end{align*}
For equality one must have
$\gamma_j=\epsilon_{s',j}+(\alpha-s')/d$ for every $j$.
Integrality forces $s'=s$, and then there is just the one choice
\eqref{eq:indices}. Every indicated column has height at least
$h_\alpha$. Its factors have different names, so the selected
product occurs with coefficient one. For each scalar coefficient
of $u$ in that product the possible distributions of the power
of $u$ give distinct monomials.

A variable name records $s,j$, and the column $\beta_j$ determines
$v=\beta_j-\epsilon_{s,j}$. Together these determine $\alpha$.
This proves disjointness.
\end{proof}

The family in Lemma~\ref{lem:separate} is obtained by changing
coordinates and multiplying each scalar equation by a nonzero
factor for $\tau\ne0$. After setting some input coefficients equal
to zero the same divisions are still valid. The displayed product
may then have initial zero coefficients. We next determine exactly
which outputs remain to be imposed. Only dimensions of zero fibres
will be transferred, so we need no assertion that the displayed
equations generate a full initial ideal.

\subsection{Orders in the final parameter}

\begin{lemma}\label{lem:product}
Let $h\ge1$. For $1\le j\le d$ let $x_j$ be an independent
polynomial of degree below $h_j\ge h$ with coefficients below
degree $a_j\ge0$ set to zero. On this input space the condition
\[
  x_1\cdots x_d=0\pmod {u^h}
\]
has codimension $(h-\sum_j a_j)_+$.
\end{lemma}

\begin{proof}
If $\sum_j a_j\ge h$ the assertion is immediate. Otherwise we
can discard terms at degree $h$ and higher. Cap the order of the
zero polynomial at $h$. The solution set is a union of coordinate
subspaces obtained by requiring orders at least $b_j$ with
$a_j\le b_j\le h$ and $\sum_j b_j\ge h$. Their codimensions are
$\sum_j(b_j-a_j)$. Equality in the minimum is attained by adding
$h-\sum_j a_j$ units to a single $a_j$. This argument concerns
the underlying dimension and makes no reducedness claim.
\end{proof}

\begin{example}\label{ex:order}
For $d=3$ and $h=7$, lower orders $2,1,1$ leave precisely three
conditions. They may be supplied by increasing one order by three
or by increasing all three orders by one. Both subspaces have the
same codimension. The entire zero scheme can have multiplicity
along such subspaces, which is why we later obtain reducedness of
the integral jets from their smooth open set.
\end{example}

\section{The sharp dimension theorem}\label{sec:threshold}

\subsection{Every input order at once}

Place the forms $f_{d_i}^\circ$ in separate variable groups inside
$k^n$ and leave any unused variables free. This gives the tuple
$f^\circ\in\mathcal P_n$ used below.

\begin{proposition}\label{prop:special}
For $n\ge N$ the tuple $f^\circ$ satisfies
Theorem~\ref{th:main}\textup{(iii)} for every $A$ with
$\edim A\le r$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:reduction} assume $A$ monomial. Fix $e$.
On $(\mm_A^e)^{\oplus n}$ the column indexed by $\beta$ has
all coefficients of $u$ below $(e-\abs\beta)_+$ set to zero.
After a joint degeneration as in Lemma~\ref{lem:separate}, the
selected product at $\alpha$ for a degree-$d$ equation has sum of
required orders
\[
        \sum_j(e-\abs{\beta_j})_+=(de-\abs\alpha)_+
\]
by \eqref{eq:balanced}. Its vanishing to height $h_\alpha$
therefore costs exactly
\[
  \big(h_\alpha-(de-\abs\alpha)_+\big)_+
  =\#\{b:0\le b<h_\alpha,\ \abs\alpha+b\ge de\}.
\]
This includes the case where one required input column vanishes
identically. Before specialization every output coefficient below
that range was already zero since the values lie in $\mm_A^{de}$.

The products are disjoint across $\alpha$ and across equations.
The codimensions in the special fibre add to
$\sum_i \dim_k\mm_A^{d_i e}$. The nonzero members of the family
are isomorphic to the original zero locus on the prescribed
subspace. Lemma~\ref{lem:compare} bounds its dimension from above
by the computed dimension. Lemma~\ref{lem:height} finishes the
proof.
\end{proof}

\begin{remark}
For vertex jets only, the saving over the unconstrained count can
be read one factor at a time. At $e=1$ and $\alpha=dv+s$ the
number of indices $\beta_j=0$ is $(d-\abs\alpha)_+$. In particular,
when $v=0$ and $\abs s\ge d$ there is no such index. If each row
of Figure~\ref{fig:cycle} were started at the first position,
overlaps could leave a zero index even for $\abs s\ge d$.
The continuous cyclic assignment prevents this loss.
\end{remark}

For each monomial test the good coefficients form a nonempty
open by Proposition~\ref{prop:special} and
Corollary~\ref{cor:reduction}. Their countable intersection
contains $f^\circ$. The open of smooth projective complete
intersections is nonempty as well. For completeness, at a fixed
projective point, vanishing imposes $c$ conditions on $\mathcal
P_n$, and the rows of first derivatives on a projective chart
are then arbitrary. This follows by using in coordinates at
$[1:0:\cdots:0]$ the monomials $x_1^{d_i}$ and
$x_1^{d_i-1}x_j$, $j>1$. The locus of $c$-by-$(n-1)$ matrices
of rank below $c$ has codimension $n-c$. Thus the incidence of
singular points has dimension at most $\dim\mathcal P_n-1$.
Its image is closed by properness. The projective dimension theorem
ensures nonemptiness of the intersection. This proves the assertion
in every characteristic.

\subsection{The open set of jets over smooth points}

For a smooth projective complete intersection in this range, the
punctured affine cone is smooth and irreducible. Indeed all
projective components have dimension $n-c-1$ and two such
components would meet since $n\ge4c$. Intersecting components are
incompatible with smoothness. The punctured cone is locally the
product of this projective variety with $\mathbb G_m$ on standard
charts. The affine equations form a regular sequence, and the
cone is reduced by unmixedness and generic smoothness.

Over a smooth point, the fibre of the evaluation map is an
iterated affine bundle. To see the lifting step take a quotient
$A\to A'$ by a one-dimensional ideal $K$ in the maximal ideal
annihilated by $\mm_A$. Choose a vector-space splitting. Lifts of
an $A'$-tuple differ by elements of $K^{\oplus n}$. The change
in the equations is the Jacobian at the residue point applied to
that difference, since $K^2=0$. A nonzero $c$-row minor permits
one to solve for $c$ coordinates on the corresponding open set.
The remaining $n-c$ coordinates vary freely. Such quotients
successively reduce $A$ to $k$. It follows that the jets over
the punctured cone form a smooth irreducible open of dimension
$(n-c)L$.

\begin{proof}[Proof of the positive part of Theorem~\ref{th:main}]
Use the simultaneous open conditions for the height tests and
smoothness above. This proves part (iii). The cases $e=0,1$ of
\eqref{eq:power} give the full dimension and the vertex dimension.
Their difference is \eqref{eq:vertex}, positive by
\eqref{eq:estimate} and \eqref{eq:box}. No component can lie
over the vertex. The open just described is irreducible, so its
closure is the entire scheme. The regular sequence gives a
Cohen--Macaulay ring with no embedded primes. Since it is
generically reduced, it is reduced.

At any vertex jet, every partial derivative of every $f_i$ takes
values in $\mm_A$. The differential of the full map has image in
$\mm_A^{\oplus c}$ and is not surjective. The Jacobian criterion
gives precisely the singular set asserted in part (ii). The
normality conclusion follows from Serre's criterion
\cite{Mat,Stacks}. The bounded-length assertion follows from the
finiteness in Corollary~\ref{cor:reduction}.
\end{proof}

\begin{corollary}\label{cor:normal}
For the very general systems of Theorem~\ref{th:main}, all these
jets are normal except for the possibility
\[
  c=1,\qquad d_1=r=2,\qquad n=4,\qquad \edim A=2.
\]
In this case they are indeed nonnormal.
\end{corollary}

\begin{proof}
The number of omitted indices in \eqref{eq:box} is one for
$r=d=2$. For $r\ge3$ two distinct permutations of
$(d-1,1,0,\ldots,0)$ are omitted. For $r=2$, $d\ge3$, the two
indices $(d-1,1)$ and $(1,d-1)$ are omitted. Thus codimension
one can occur only for the listed parameters. There $b_A(2)=3$
and the singular locus has codimension one. Normality would imply
regularity in codimension one.
\end{proof}

\subsection{A rectangular obstruction below the threshold}

\begin{proof}[Proof of necessity in Theorem~\ref{th:main}]
For a positive integer $j$ take
\[
 R_j=k[t_1,\ldots,t_r]/(t_1^{Dj},\ldots,t_r^{Dj}),\qquad
 L_j=(Dj)^r .
\]
Writing $B_r(a)=\binom{a+r-1}{r}$, we have
$b_{R_j}(a)=B_r(a)$ whenever $a\le Dj$. Require the $n$
coordinates to belong to $\mm_{R_j}^{j}$. The cost is
$nB_r(j)$. The values of $f_i$ now lie in $\mm_{R_j}^{d_i j}$.
The zero tuple is a solution, so the height theorem gives
\begin{equation}\label{eq:necessary}
 \dim J_{R_j}(X)\ge
 (n-c)L_j+\sum_i B_r(d_i j)-nB_r(j).
\end{equation}
The correction term is a polynomial in $j$ with leading
coefficient $(N-n)/r!$. When $n<N$ it is positive for all large
$j$. The nonempty smooth open of $X$ gives a corresponding open
of jets of dimension $(n-c)L_j$ by the lifting argument. Hence
these $r$-fold iterated jets cannot have pure dimension.
\end{proof}

This proof also gives a normalized gap of at least
$(N-n)/(r!D^r)$ in the limit inferior along these rectangles
when $n<N$. At $n=N$ the leading term of the correction vanishes.
The strict vertex estimate, even at equality, uses the distribution
of residues in the proof of sufficiency.

\section{Convex order conditions}\label{sec:convex}

We now use $A$ of embedding dimension at most $r-1$, with
Hilbert function $h_A(j)$ and length $L$. The remaining variable
$u$ is available to measure the order of an arc. The next theorem
keeps track of many order conditions at once. It will give the
discrepancy calculation by a two-parameter specialization.

\subsection{The input and output filtrations}

Fix $e\ge0$. Let $\rho$ be a nonnegative integer function on
$\{e,e+1,\ldots\}$ which is nonincreasing and satisfies
\[
 \rho(j+1)-\rho(j)\ge \rho(j)-\rho(j-1)\qquad(j>e).
\]
Regard levels below $e$ as forbidden. In a basis adapted to the
powers of the maximal ideal, give entries at level $j$ the
lower order bound $\rho(j)$ in $u$. More intrinsically, in the
space of polynomials modulo $u^H$ set
\begin{equation}\label{eq:profile}
 U_\rho(H)=
 \sum_{j\ge e} \mm_A^j\otimes u^{\rho(j)}k[u]/(u^H)
 \ \subset\ \mm_A^e\otimes k[u]/(u^H).
\end{equation}
We interpret the second factor in the sum as the image of the
ideal generated by the indicated power. In particular it vanishes
for $\rho(j)\ge H$. In an adapted basis the summands assigned to
an index at level $a\ge e$ allow precisely the coefficients of
orders at least $\rho(a)$, since the minimum over $e\le j\le a$
occurs at $a$. Thus the construction is independent of the choice
of basis.

For $d\ge2$ and $a\ge de$ define
\begin{equation}\label{eq:infconv}
 \rho_d(a)=(d-s)\rho(q)+s\rho(q+1),\qquad
     a=dq+s,\qquad 0\le s<d.
\end{equation}
Equivalently, $\rho_d(a)$ is the minimum of
$\sum_j\rho(a_j)$ over $a_j\ge e$, $\sum_j a_j=a$ with $d$
summands. If two indices differ by at least two, moving a unit
from the larger to the smaller does not increase the sum by
convexity. Repetition terminates at the balanced list, where
\eqref{eq:infconv} is the value. The function $\rho_d$ is
nonincreasing. It is also convex, since its successive differences
repeat each difference for $\rho$ exactly $d$ times.

\begin{lemma}\label{lem:output}
In $A[u]/(u^H)$ the $d$th ideal power of $U_\rho(H)$ is
$U_{\rho_d}(H)$, with forbidden levels below $de$ in the latter
space.
\end{lemma}

\begin{proof}
The space in \eqref{eq:profile} is a sum of ideals. Multiplying
$d$ summands gives
$\mm_A^{\sum_j a_j}\otimes (u^{\sum_j\rho(a_j)})$.
The equality of powers
$\prod_j\mm_A^{a_j}=\mm_A^{\sum_j a_j}$ is equality of ideals
spanned by products. Grouping by the total index and taking the
least order among summands with a fixed total gives the result.
\end{proof}

\begin{theorem}[Mixed orders]\label{th:mixed}
Let $n\ge N$. For very general $f$ and also for $f^\circ$, the
following holds for every $A$ of embedding dimension at most
$r-1$, $e,\rho$ as above, and any integers
$0\le M_i\le H$ with $H\ge1$. The evaluation map
\begin{equation}\label{eq:mixed}
 U_\rho(H)^{\oplus n}
 \longrightarrow
 \bigoplus_i U_{\rho_{d_i}}(M_i),\qquad
 x\longmapsto \big(f_i(x)\bmod u^{M_i}\big)_i
\end{equation}
is faithfully flat with complete intersection fibres. The summand
at $M_i=0$ means zero. The codimension of the zero fibre inside
$(\mm_A^e\otimes k[u]/(u^H))^{\oplus n}$ is
\begin{equation}\label{eq:cost}
 n\sum_{j\ge e}h_A(j)\min(H,\rho(j))+
 \sum_i\sum_{j\ge d_i e}h_A(j)(M_i-\rho_{d_i}(j))_+ .
\end{equation}
\end{theorem}

\begin{proof}
The map takes values in the claimed space by
Lemma~\ref{lem:output}. For monomial $A$ write its $r-1$ basis
variables as $z$. The additional truncation by $u^H$ gives
height $H$ at every retained index of $A$. Apply the degeneration
of Lemma~\ref{lem:separate} to $f^\circ$ with the specified input
and output constraints in place.

For the equation of degree $d=d_i$, an output index $\alpha$
with $\abs\alpha<de$ vanishes for all inputs. At a remaining
index, all selected $\beta_j$ have degree at least $e$ since they
are balanced. Their required orders sum to
$\rho_d(\abs\alpha)$. By Lemma~\ref{lem:product} the cost is
$(M_i-\rho_d(\abs\alpha))_+$. The height of every available
column is at least $M_i$, and if an input constraint kills a
column the cost is zero. Disjointness gives the second sum in
\eqref{eq:cost} relative to the constrained input. The first
sum is precisely the linear cost of the constraints on the input.

Lemma~\ref{lem:compare} and the height test now apply as before.
For each monomial test and choices of parameters this is an open
condition on $f$ containing $f^\circ$. There are only countably
many finite lists of integer data. In fact for a fixed $A,H$
only the orders through the last nonzero level, capped at $H$,
affect the subspaces. To transfer to a nonmonomial $A$ use
Lemma~\ref{lem:monomial} on $A$ alone. All the spaces
\eqref{eq:profile} remain constant in adapted coordinates,
including the corresponding output spaces. The same
semicontinuity and height comparison give the claim.
\end{proof}

\subsection{Contact of two coordinate ideals}

Write $E_e=(\mm_A^e)^{\oplus n}$ and
$Z_e=V(f|_{E_e})$ for the complete intersection defined in
\eqref{eq:restricted}. View $E_{e+1}\subset E_e$ and the origin
as linear subspaces. Their ideals in $E_e$ will be denoted by
$I_e$ and $J_e$. The notation $J_e$ in this section refers to
an ideal, as distinguished from an ordinary jet functor with an
argument.

Let $a,b$ be nonnegative integers. Require an arc in $E_e$ to
have order at least $a$ on $J_e$ and at least $a+b$ on $I_e$.
Equivalently all input coordinates vanish to order at least $a$,
and those recording level $e$ vanish to order at least $a+b$.
This is the convex choice
\[
 \rho(j)=a+b\,\mathbf 1_{j=e},\qquad
 \rho_d(j)=da+b\,(d(e+1)-j)_+\quad(j\ge de).
\]
Write
\begin{align}
 L_e&=L-b_A(e),&
 C_e&=\sum_i L_{d_i e},\label{eq:Le}\\
 T_e&=n L_e-\sum_i d_i L_{d_i e},&
 D_e&=n h_A(e)-\sum_i\sum_{j\ge d_i e}
                  (d_i(e+1)-j)_+ h_A(j).
 \label{eq:TD}
\end{align}
Here $C_e$ counts the scalar equations on $E_e$. For $e=0$,
$T_0=H_A$ and $D_0=\Delta_A$, by the identity
\begin{equation}\label{eq:sumhilbert}
 \sum_{j\ge0}(d-j)_+ h_A(j)
 =\sum_{a'=1}^{d} b_A(a').
\end{equation}
The two sides count pairs consisting of a level $j$ basis vector
and an integer strictly above $j$ and at most $d$.

For a smooth affine space the codimension of an arc cylinder is
the codimension in sufficiently long finite jets. This is
independent of the truncation length because the higher
coefficients are free. In addition to the two order requirements,
impose order at least $M$ on all scalar equations of $Z_e$.
Let $K_e(a,b,M)$ be the codimension of this cylinder. Taking
$H\ge\max(1,M,a+b)$ and all $M_i=M$ in
Theorem~\ref{th:mixed} gives
\begin{align}
 K_e(a,b,M)
  &= n L_e a+n h_A(e)b \notag\\
  &\quad+\sum_i\sum_{j\ge d_i e}h_A(j)
       \big(M-d_i a-b(d_i(e+1)-j)_+\big)_+ .
 \label{eq:cylinder}
\end{align}
In particular
\begin{equation}\label{eq:inf}
 \inf_{M\ge0}\{K_e(a,b,M)-C_e M\}=T_e a+D_e b.
\end{equation}
Indeed each scalar output contributes the negative of a minimum
after subtracting $M$. All minima stabilize simultaneously for
$M\ge D(a+b)$. This avoids any interchange of a limit with a
family of centres.

\begin{example}[Two equations]\label{ex:orders}
Let $r=3$, $(d_1,d_2)=(2,3)$ and $n=35$. Take
$A=k[z_1,z_2]/(z_1,z_2)^3$. Then $h_A=(1,2,3)$ and $L=6$.
For $e=0$ and $a=1,b=2$, the three output orders in degree
two are $6,4,2$ and in degree three are $9,7,5$. They occur with
multiplicities $1,2,3$ for each row. At $M=7$ the total output
cost is
\[
 (1+2\cdot3+3\cdot5)+(0+2\cdot0+3\cdot2)=28.
\]
The input cost is $35(6+2)=280$. Here $C_0=12$,
$T_0=180$ and $D_0=21$. Thus $K_0-12M=224$, still two above the
eventual value $180+2\cdot21=222$. The difference is due solely
to the constant output in degree three, whose requested order of
nine exceeds the truncation length.
\end{example}

\subsection{A counting interpretation}

For monomial $A$ of embedding dimension at most $r-1$ we may
apply the construction of Section~\ref{sec:cyclic} with no $u$,
or equivalently with every nonzero height one. Each scalar output
at level $j\ge de$ selects a product on $d$ distinct input
variables. Of these precisely $(d(e+1)-j)_+$ have level $e$,
by balanced division. Distinct products use disjoint variables.
Thus $T_e$ counts all unused input variables and $D_e$ those
unused at the first allowed level. By Lemma~\ref{lem:monomial}
the same numerical inequalities hold for every $A$,
\begin{equation}\label{eq:chain}
    0\le D_e\le T_e .
\end{equation}
In particular to bound $\Delta_A$ from below, use
\eqref{eq:estimate} with $r-1$ variables in
\eqref{eq:sumhilbert}. Summing the binomial coefficients yields
\[
 P_A\le\sum_i\binom{d_i+r-1}{r}<N\le n .
\]
This proves the positivity assertions following
\eqref{eq:deltas}. The losses at level zero can exhaust the
one-unit slack in the case $r=d=2$ of a single quadric in four
variables. For a different number of variables the formula
automatically includes the extra free coordinates.

\section{Reduced fibres with one fewer parameter}\label{sec:reduced}

At the highest embedding dimension we used the smooth part of $X$
to prove reducedness of $J_A(X)$. At lower embedding dimension
one can prove reducedness even for restricted maps, where that
open set may be absent. We give this argument separately because
it also clarifies what can be transferred under the degenerations.

\begin{theorem}\label{th:reduced}
For $n\ge N$ and very general $f$, if $\edim A\le r-1$, then
every geometric fibre of every map \eqref{eq:restricted} is
reduced. The same holds for the split tuple $f^\circ$.
\end{theorem}

\begin{proof}
First consider zero fibres. For a monomial algebra in $r-1$
variables take $H=1$ in the description by columns and use
$f^\circ$. On $E_e$ the selected equation at every output index
of degree at least $de$ is a squarefree monomial, and these
monomials use pairwise disjoint variables. Their ideal is radical.
Indeed a monomial outside it misses at least one variable from
each product. The prime generated by one such missed variable
per product contains the ideal and excludes the monomial.
Intersecting the resulting coordinate primes recovers the ideal,
as intersections of monomial ideals can be checked on monomials.

We explain the transfer of reducedness. For a homogeneous regular
sequence of length $C$ on an $m$-space with $m>C$, reducedness
is equivalent to the locus on the zero fibre where the Jacobian
has rank below $C$ having dimension less than $m-C$. This follows
from density of the smooth locus of a reduced variety over a perfect field,
the Jacobian criterion, and the absence of embedded primes in a
complete intersection. For a varying list of fixed positive
degrees the rank-drop locus is homogeneous and closed, being cut
out by the equations and full minors. Projectivizing these
equations as in Lemma~\ref{lem:compare} gives the requisite open
condition. When $C=0$ reducedness is automatic. If $C>0$, each
scalar equation in the selected system uses at least two
independent variables, so $m\ge2C$. This inequality depends only
on the dimensions, and survives all the changes in the argument.

Transfer first from the disjoint monomials to the split tuple,
then to the open for each monomial algebra, and then through
Lemma~\ref{lem:monomial} to any test algebra. This proves the
zero-fibre assertion with the stated quantifiers.

For the other fibres write the input polynomial ring as $S$, the
scalar list as $(g_1,\ldots,g_C)$, and the prescribed target as
$(b_1,\ldots,b_C)$. Let $R_b=S/(g_i-b_i)_i$ with its filtration
by total degree. There is a graded surjection
\begin{equation}\label{eq:filtered}
 S/(g_i)_i\twoheadrightarrow\gr R_b.
\end{equation}
To see it is an isomorphism, take the homogeneous free basis from
Lemma~\ref{lem:height}. Its images form a vector-space basis in
every fibre, and those of degree at most $j$ span the $j$th
filtered piece. Indeed a homogeneous polynomial of degree at most
$j$ expands in the free basis with no basis element of higher
degree, and specializing the target variables to constants
preserves this bound. Conversely the images of the indicated
basis elements belong to the piece. Thus the graded dimensions
in \eqref{eq:filtered} agree. A nonzero nilpotent in $R_b$
would give a nonzero nilpotent leading class in the associated
graded ring. This proves the theorem after any algebraically
closed field extension.
\end{proof}

\begin{corollary}\label{cor:ambientjets}
In this lower range all ordinary jets of every geometric fibre in
Theorem~\ref{th:reduced} have the expected dimension and are
complete intersections.
\end{corollary}

\begin{proof}
An ordinary $(H-1)$-jet of the fibre over $b$ is the fibre over
the constant polynomial $b$ of \eqref{eq:mixed} for
$\rho(j)=0$ on $j\ge e$, with each $M_i=H$. Its source and target
dimensions are $H$ times the untruncated dimensions. Apply
Theorem~\ref{th:mixed}.
\end{proof}

The corollary gives an expected-dimension statement even if the
restricted fibre has several components. Rational singularities
for the full jet scheme below use irreducibility in addition to
these dimension estimates.

\section{Minimal log discrepancies}\label{sec:discrepancy}

Throughout this section the field has characteristic zero.
We first do the calculation in a smooth affine space. The
result applies to all $e$ and includes centres on which the
restricted complete intersection is not known to be normal.

\subsection{Order conventions}

For an effective pair on a normal Gorenstein variety $V$ and
a proper closed set $S$, we take the minimal log discrepancy
along $S$ to be the infimum over divisorial valuations with
centre contained in $S$. The quantity attached to a divisor $E$
on a smooth model $V'\to V$ is
\[
 1+\ord_E(K_{V'/V})-\sum_i a_i\ord_E(\mathfrak c_i)
\]
for the pair of ideals $\prod_i\mathfrak c_i^{a_i}$.
We use $-\infty$ for negative minimal log discrepancy as usual
in dimension at least two. For varieties and ideals defined over
a field of characteristic zero, we may work after passing to an
algebraically closed field. All codimensions of cylinders used
below are those of finite truncations.

For a smooth $V$ the formula of \cite[Remark 7.5]{EM}, in the
notation of \cite{EMY,ELM}, takes the form
\begin{equation}\label{eq:arc}
 \inf_{\mathbf m\in\NN^s}
 \left\{
 \codim\left(\Cont^{\ge1}(S)\cap
       \bigcap_i\Cont^{\ge m_i}(\mathfrak c_i)\right)
     -\sum_i a_i m_i\right\}.
\end{equation}
Here $\Cont^{\ge m}(\mathfrak c)$ means the arcs on which every
generator of $\mathfrak c$ has order at least $m$. The condition
$\Cont^{\ge1}(S)$ means that the arc starts in $S$, and only
the closed support matters for it. Formula \eqref{eq:arc} uses
lower bounds on contact orders. Thus equalities of orders never
have to be imposed on the singular jet space itself.

\subsection{The ambient calculation}

Keep $e$ for which $L_e>0$. Then $h_A(e)>0$ by Nakayama.
Write $\mathfrak c_e$ for the ideal of $Z_e\subset E_e$ generated
by the $C_e$ scalar equations. If $C_e=0$ omit that ideal and its
factor in the following formulas. For clarity the two closed
centres in the affine input space will be
\[
 S_1=E_{e+1}\cap Z_e,\qquad S_0=\{0\}.
\]

\begin{proposition}\label{prop:ambient}
Under the assumptions of Theorem~\ref{th:mixed}, put
\[
 d'=D_e-s,\qquad t'=T_e-s-t
\]
for $s,t\ge0$. If $d',t'\ge0$, then
\begin{align}
 \mld_{S_1}(E_e,\mathfrak c_e^{C_e}I_e^sJ_e^t)
     &=\min(d',t'),\label{eq:ambient1}\\
 \mld_{S_0}(E_e,\mathfrak c_e^{C_e}I_e^sJ_e^t)
     &=t'.\label{eq:ambient0}
\end{align}
If one of $d'$ and $t'$ is negative, both infima are
$-\infty$.
\end{proposition}

\begin{proof}
For $S_1$ write $a$ for the required order of $J_e$ and $v$
for that of $I_e$. Since $I_e\subset J_e$, if $v<a$ one can
raise $v$ to $a$ without changing the cylinder. If $v=0$ the
centre condition allows raising it to one. Both changes can only
decrease the expression in \eqref{eq:arc}. Thus the infimum is
unchanged by setting $v=a+b$ for $b\ge0$ and imposing $a+b\ge1$.
Likewise we may take the order $M$ of $\mathfrak c_e$ to be at
least one if $C_e>0$. Conversely these conditions imply that the
arc starts in $S_1$. For $S_0$ the analogous condition is
$a\ge1$ and $b\ge0$.

The codimension is exactly $K_e(a,b,M)$. Subtract $C_e M$
and take the infimum over $M$, using \eqref{eq:inf}. Large
$M$ attain that infimum and already impose the centre condition
on the equations. For $C_e=0$ the same formula holds because
there are no output terms. After subtracting $s(a+b)+ta$ the
remaining expression is
\begin{equation}\label{eq:two}
          a(T_e-s-t)+b(D_e-s).
\end{equation}
If either coefficient is negative, sending the corresponding
integer to infinity proves the assertion. Otherwise for $S_1$
the minimum is attained at $(1,0)$ or $(0,1)$, and for $S_0$
it is attained at $(1,0)$.
\end{proof}

The formula uses the ambient ideal with exponent exactly equal to
the number of equations. If a fibre of a restricted map fails
normality, the ambient result still applies to the zero fibre
with this exponent. One should not infer a statement on the
ordinary canonical divisor of a nonnormal space from it.

\subsection{Inversion of adjunction}

\begin{proof}[Proof of Theorem~\ref{th:centres}\textup{(i)}]
Take $e=0$. The variety $Y$ has dimension $(n-c)L\ge 3$.
It is a normal local complete intersection in $E_0$ of
codimension $cL$. Normality follows from
Corollary~\ref{cor:normal}, since our test has embedding dimension
at most $r-1$. The ideals $I_0,J_0$ restrict to $\aaI,\bbI$.
Neither vanishes identically on $Y$, since the smooth punctured
cone has constant jets.

By inversion of adjunction for locally complete intersections
\cite{EMlci}, in the form of \cite[Theorem 8.1]{EM}, for
$S=W$ or $\{o\}$,
\[
 \mld_S(Y,\aaI^s\bbI^t)=
 \mld_S(E_0,\mathfrak c_0^{cL}I_0^s J_0^t).
\]
The auxiliary non-lci ideal in that theorem is the unit ideal
for a local complete intersection. Proposition~\ref{prop:ambient}
now gives exactly the two formulas in the theorem, and also
detects failure of log canonicity outside the region. Outside
$W$ the variety is smooth and both ideals are units. This proves
the global assertion.

With $s=t=0$ the discrepancy bound along $W$ is $\Delta_A\ge1$.
Every exceptional divisor whose centre meets the smooth open has
log discrepancy at least two there. The Gorenstein variety $Y$
therefore has canonical singularities, terminal if $\Delta_A\ge2$.
One can also see rationality directly from the irreducibility
criterion of \cite{canonical}. Every ordinary jet of $Y$ is a
generalized jet of $X$ with algebra $A\otimes k[u]/(u^H)$ of
embedding dimension at most $r$ by \eqref{eq:iterate}. All are
irreducible by Theorem~\ref{th:main}.
\end{proof}

\begin{corollary}\label{cor:terminal}
In characteristic zero, in the range of
Theorem~\ref{th:centres}, $Y$ fails to be terminal precisely when
\[
     c=1,\quad d_1=r=2,\quad n=4,\quad \edim A=1.
\]
The log canonical thresholds of the vertex and origin ideals
are $\Delta_A$ and $H_A$, respectively.
\end{corollary}

\begin{proof}
The only way $\Delta_A$ can be one is the single omitted index
case of \eqref{eq:box}, with equality for the bound on $P_A$.
At $d=r=2$ this requires $b_A(2)=2$. Conversely these conditions
give $\Delta_A=1$. Since $W$ has codimension at least two in
$Y$, divisors centred inside it are exceptional. The log
discrepancies for the empty boundary are integers, so an infimum
of one there rules out terminal singularities. The thresholds
follow by setting one exponent to zero in \eqref{eq:region}.
\end{proof}

\subsection{Reading the boundary}

For $0<\Delta_A<H_A$ the region has four vertices
\[
 (0,0),\quad(\Delta_A,0),\quad
 (\Delta_A,H_A-\Delta_A),\quad (0,H_A).
\]
These are inclusive even along the vertical boundary. The contact
order $a=0,b=1$ detects the constraint independent of $t$.
The order $a=1,b=0$ detects the diagonal. When the two ideals
coincide only the diagonal is needed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.47cm]
\fill[sea!12] (0,0)--(4,0)--(4,6)--(0,10)--cycle;
\draw[->,ink] (-0.3,0)--(11.3,0) node[right] {$s$};
\draw[->,ink] (0,-0.3)--(0,11.2) node[above] {$t$};
\draw[very thick,sea] (0,10)--(4,6)--(4,0);
\draw[dashed,gray] (4,6)--(10,0) (4,6)--(0,6);
\foreach \x in {4,10}{\node[below] at (\x,0) {$\x$};}
\foreach \y in {6,10}{\node[left] at (0,\y) {$\y$};}
\node[anchor=west,sea] at (5,7.8) {$s+t\le10$};
\node[anchor=west,sea] at (5,2) {$s\le 4$};
\foreach \x in {0,1,2,3,4}{
  \pgfmathtruncatemacro{\topv}{10-\x}
  \foreach \y in {0,...,\topv}{\fill[ink] (\x,\y) circle (1.55pt);}
}
\end{tikzpicture}
\caption{The first ordinary jets of a quadric cone in seven
variables, with $r=2$, $A=k[z]/(z^2)$. The shaded region uses
$\Delta_A=4$, $H_A=10$. The dots correspond to the splitting
test at $q=2$ in characteristic two.}
\label{fig:polygon}
\end{figure}

\begin{example}[Ordinary jets at the threshold]\label{ex:cubic}
Let $c=1$, $r=2$, and $A=k[z]/(z^L)$. For degree $d$,
\[
  P_A=\sum_{j=1}^{d}\min(j,L)
  =\begin{cases}
       Ld-L(L-1)/2 & L\le d,\\
       d(d+1)/2 & L\ge d.
    \end{cases}
\]
In particular if $d=3$ and $n\ge9$, the vertex minimal log
discrepancy is $n-3,n-5,n-6$ at lengths $1,2,\ge3$.
These values agree with the arbitrary smooth cubic calculation
of \cite{Cubic}. In contrast the minimal log discrepancy at the
zero tuple grows linearly as $L(n-3)$.

For degree two and $L=2$, the vertex bound is $n-3$ while the
origin bound is $2(n-2)$. At $n=4$ the singular locus has
codimension two, and the discrepancy along it gives exactly the
nonterminal case of Corollary~\ref{cor:terminal}.
\end{example}

\section{Frobenius splitting and complete intersections}\label{sec:trace}

We now work over an algebraically closed field of characteristic
$p>0$. In particular $k$ is perfect and the Frobenius on every
finitely generated $k$-algebra is finite. The splitting bounds
will be proved at the origin by keeping track of individual
monomials. We include the algebraic details to distinguish a
surviving monomial from a putative term which cancels.

\subsection{The trace test}

For a ring $R$ of characteristic $p$, let $F_*^\nu R$ be the
additive group of $R$ with action $a\cdot F_*^\nu b=F_*^\nu(a^q b)$
for $q=p^\nu$. For an ideal $I$, $I^{[q]}$ denotes the ideal
generated by $q$th powers of elements of $I$. We say $g\in R$
admits a splitting at level $\nu$ if some $R$-linear map
$F_*^\nu R\to R$ takes $F_*^\nu g$ to $1$.

Let $S=k[x_1,\ldots,x_m]$, $\nn=(x_1,\ldots,x_m)$, and let
$g_1,\ldots,g_C$ be a homogeneous regular sequence of positive
degrees. Put $I=(g_1,\ldots,g_C)$ and $G=\prod_i g_i$, taking
$G=1$ for the empty sequence.

\begin{lemma}[Complete intersection trace test]\label{lem:fedder}
A polynomial $h$ admits a splitting modulo $I$ at the localization
at $\nn$ at level $\nu$ if and only if
\begin{equation}\label{eq:fedder}
             h G^{q-1}\notin\nn^{[q]}.
\end{equation}
If $hG^{q-1}$ is homogeneous of degree $m(q-1)$ with nonzero
coefficient at $(x_1\cdots x_m)^{q-1}$, there is a splitting
over $S/I$ without localization.
\end{lemma}

\begin{proof}
The monomials $F_*^\nu x^\alpha$, $0\le\alpha_i<q$, form a
free $S$-basis. The trace $\Tr_q$ sends the basis vector with
all $\alpha_i=q-1$ to one and the others to zero. The dual
functional for a particular $\alpha$ is obtained by multiplying
the argument inside $F_*^\nu$ by $x^{(q-1)\mathbf1-\alpha}$
before taking the trace. In particular all functionals are
$\Tr_q(F_*^\nu(h'\,\cdot))$ for suitable multipliers $h'$.
This remains true on localization. For any ideal $J$ all such
functionals take $F_*^\nu a$ into $J$ exactly when
$a\in J^{[q]}$, by the free basis.

A map on the quotient lifts to an $S$-linear map on $F_*^\nu S$
since the module is free. The multiplier of a lift must belong
to $(I^{[q]}:I)$, since the trace of its product with every
element of $I$, hence also every multiple of such an element,
lies in $I$. The same criterion suffices for descent.

In this case
\begin{equation}\label{eq:colon}
 (I^{[q]}:I)=I^{[q]}+(G^{q-1}).
\end{equation}
Indeed this is immediate by inspecting monomials for the ideal
of coordinates in a polynomial ring on $C$ variables. Apply
the free extension in Lemma~\ref{lem:height} sending those
variables to the $g_i$. The colon is the kernel, modulo
$I^{[q]}$, of the simultaneous multiplication maps by those
variables and hence commutes with this flat extension. The
identity also holds after localization.

In the local ring a splitting is equivalent to obtaining a unit
from some functional applied to $h$. The preceding trace
description and \eqref{eq:colon} give \eqref{eq:fedder}.
Membership in $\nn^{[q]}$ can be tested before localization
since this ideal is $\nn$-primary. For the last assertion the
trace with multiplier $G^{q-1}$ gives a nonzero scalar, since
no other monomial of total degree $m(q-1)$ has every exponent
congruent to $q-1$ modulo $q$. Divide the functional by that
scalar.
\end{proof}

\subsection{A product with the least possible residue degree}

Apply this notation to the maps on $E_e$ of
Section~\ref{sec:convex} with $\edim A\le r-1$. Choose a basis
of $A$ adapted to $\mm_A^\bullet$ and give variables in $E_e$
the levels $j\ge e$ of the corresponding basis elements. There
are $m=nL_e$ input variables. The output coordinates in degree
$d_i$ have levels $j\ge d_i e$. Define $G$ using all $C_e$
scalar output polynomials.

A monomial in a scalar equation of level $j$ is a product of
$d_i$ variables whose levels sum to at most $j$. Indeed the
product in $A$ belongs to the power given by that sum. To see
its coefficient at level $j$ in an adapted basis, that power
cannot be deeper than $j$. This conclusion holds also when the
algebra has nonhomogeneous relations. The number of factors of
level $e$ is therefore at least
\[
       (d_i(e+1)-j)_+.
\]
Every monomial in $G$ uses at least
\[
        P_e'=n h_A(e)-D_e
\]
variables of level $e$, counted with multiplicity. Its total
degree is $m-T_e$. Vanishing coefficients can only remove
monomials from these bounds.

\begin{lemma}[Exact survival]\label{lem:survival}
For very general $f$ and all $A,e$ as above, in some adapted
coordinates there is a monomial $B$ of degree $T_e$, containing
$D_e$ factors of level $e$, such that
\begin{equation}\label{eq:nonzero}
 [ (x_1\cdots x_m)^{p-1} ]\,(BG)^{p-1}\ne0 .
\end{equation}
It can be chosen squarefree. The same holds for $f^\circ$.
\end{lemma}

\begin{proof}
First take a monomial algebra in $r-1$ variables and the split
tuple. Every output $\alpha$ of degree $\abs\alpha\ge d_i e$
has a unique minimum-weight monomial in the corresponding list
of scalar coefficients. Indeed all columns have height one in
Lemma~\ref{lem:separate}, and the balancing in
\eqref{eq:indices} uses only input levels at least $e$.
The chosen monomials are squarefree and disjoint. Their product
$U$ uses exactly $P_e'$ variables of level $e$ by the count in
\eqref{eq:chain}. Let $B$ be the product of the remaining input
variables.

The unique minimum-weight term of $G$ is $U$ with coefficient
one. In $G^{p-1}$ the coefficient of $U^{p-1}$ is still one,
because any other choice would have strictly greater weight.
Consequently \eqref{eq:nonzero} holds. For this fixed basis and
$B$, the coefficient in \eqref{eq:nonzero} is polynomial in the
parameters of $f$. Its nonvanishing is a nonempty open condition.
We include these finitely many conditions per bounded length
among the opens defining our very general set.

For an arbitrary $A$ degenerate as in
Lemma~\ref{lem:monomial}, indexing the inputs and outputs by
the retained monomials. The powers of the maximal ideal remain
constant coordinate subspaces, with their specified level
indices. At zero choose the monomial $B$ from the monomial
algebra computation for the given $f$. Keep it fixed throughout
the family. The coefficient in \eqref{eq:nonzero} is polynomial
in the degeneration parameter, since it is obtained using the
multiplication table. It is nonzero for some nonzero parameter.
The resulting algebra is isomorphic to $A$ by a diagonal change
of adapted basis, proving the assertion.
\end{proof}

\section{Exact splitting bounds}\label{sec:splittings}

\subsection{Iteration without a coefficient assumption at higher levels}

Let $R_e$ be the homogeneous coordinate ring of the affine
complete intersection $Z_e$ in $E_e$. We use the images of
$I_e,J_e$ from Section~\ref{sec:convex} also for the corresponding
ideals in $R_e$. If $L_e=0$ the ring is $k$ and both ideals
vanish. We take the zeroth power of an ideal to be the unit
ideal, including for the zero ideal.

\begin{theorem}\label{th:splittings}
Suppose $p>0$, $n\ge N$ and $\edim A\le r-1$. For very general
$f$, or for $f^\circ$, the following is true for every $e$ and
every $q=p^\nu$, $\nu\ge1$. There is an element of $I_e^a J_e^b$
admitting a splitting at level $\nu$ over $R_e$ if and only if
\begin{equation}\label{eq:integers}
           a\le(q-1)D_e,\qquad a+b\le(q-1)T_e.
\end{equation}
The criterion is unchanged if the ring and ideals are localized
at the zero tuple.
\end{theorem}

\begin{proof}
Assume $L_e>0$. Necessity can be checked at the zero tuple. Lift
the given element after clearing a unit denominator to a polynomial
in the product of the corresponding coordinate ideals in $S$.
This operation preserves the existence of a localized splitting
since multiplication inside $F_*^\nu$ by a unit is invertible.
Each monomial of the lift contains at least $a$ first-level
factors and at least $a+b$ factors in total. Multiplying by
$G^{q-1}$ costs at least $(q-1)P_e'$ further first-level factors
and exactly $(q-1)(m-T_e)$ further total factors per term.
A monomial outside $\nn^{[q]}$ has at most
$(q-1)n h_A(e)$ first-level factors and at most $(q-1)m$ total
factors. Lemma~\ref{lem:fedder} therefore implies
\eqref{eq:integers}.

For sufficiency use the monomial $B$ of
Lemma~\ref{lem:survival}. By Lemma~\ref{lem:fedder} its power
$B^{p-1}$ admits a global splitting $\psi$ at level one.
Iteration gives a map at level $\nu$ sending
$F_*^\nu B^{q-1}$ to $1$. In fact
\[
 B^{p^\nu-1}=(B^{p^{\nu-1}-1})^p B^{p-1},
\]
so applying $F_*^{\nu-1}\psi$ leaves precisely the preceding
power in the preceding Frobenius module. This proves the claim
by induction and avoids any independent choice of opens for the
higher Frobenius powers. The monomial $B^{q-1}$ belongs to
$I_e^a J_e^b$ whenever \eqref{eq:integers} holds. Choose the
first $a$ factors among the factors of level $e$, then any $b$
of the remaining factors. For $L_e=0$ both bounds vanish and the
assertion follows directly.
\end{proof}

In particular all the zero fibres in this theorem are Frobenius
split. For the other fibres take the translated equations $g_i-b_i$
as in Theorem~\ref{th:reduced}. The multiplier
$\prod_i(g_i-b_i)^{p-1}$ still gives a trace map on the quotient,
since multiplying it by any defining equation puts the product in
the Frobenius power of the defining ideal. The trace after inserting
$B^{p-1}$ is the same nonzero scalar as before. All terms in the
expansion of lower total degree have degree strictly below $m(p-1)$,
so contribute zero. This proves Frobenius splitting for every
fibre. In the translated case we make no claim of necessity of the
two inequalities.

\subsection{Strong regularity}

Recall that an $F$-finite domain $R$ is strongly $F$-regular if
each nonzero $h\in R$ admits a splitting at some level. We recall
the standard test-element argument for the precise form needed
here, following \cite{HH,Glass,MP}.

\begin{lemma}\label{lem:testelement}
Let $R$ be an affine domain over $k$. Suppose $x\ne0$, $R_x$ is
regular and $x$ admits a splitting at level one. Then $R$ is
strongly $F$-regular.
\end{lemma}

\begin{proof}
The regular $F$-finite ring $R_x$ is strongly $F$-regular
\cite{MP}. For a nonzero $h\in R$ take a level $\nu$ and a
map over $R_x$ sending $F_*^\nu h$ to one. Since $F_*^\nu R$
is finitely presented, localization commutes with the relevant
$\Hom$. Clearing a denominator gives a map
$\varphi:F_*^\nu R\to R$ sending $F_*^\nu h$ to $x^j$ for some
$j\ge0$, the equality holding in $R$ since $R$ is a domain.
A level-one splitting for $x$ iterates to splittings for
$x^{1+p+\cdots+p^{l-1}}$ at level $l$. Precomposing with
multiplication by a suitable power inside $F_*^l$ gives a
splitting of $x^j$ for large $l$. Composing that splitting with
$F_*^l\varphi$ proves the assertion for $h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:centres}\textup{(ii)}]
Take $e=0$. Theorem~\ref{th:splittings} gives the required exact
bounds. The monomial $B$ in the global splitting contains at least
one residue coordinate $x$ since $D_0=\Delta_A\ge1$.
Multiplying inside the Frobenius module by $B^{p-1}/x$ gives a
level-one splitting for $x$. In particular its class is nonzero.
The ring is a domain by Theorem~\ref{th:main}, and localization
at $x$ is regular since it lies over the punctured cone.
Lemma~\ref{lem:testelement} applies.
\end{proof}

\subsection{A sharp obstruction from weights}

The necessity at the threshold can also be seen entirely in
one fewer parameter, with a different conclusion about the
zero fibre. This extends the weight obstruction for ordinary jets
in \cite[Theorem 3.5]{ISW}.

\begin{proposition}\label{prop:Fnecessary}
Let the characteristic be positive. Assume that for all
$(r-1)$-fold iterated jets of the homogeneous system the full
scalar equations are a regular sequence and the zero fibre is
$F$-pure at the origin. Then $n\ge N$. In fact it suffices that
these hypotheses hold for the cubes of side $Dj$ for arbitrarily
large integers $j$.
\end{proposition}

\begin{proof}
Take
$A=k[z_1,\ldots,z_{r-1}]/(z_1^{Dj},\ldots,z_{r-1}^{Dj})$.
Give each coordinate at monomial $z^\beta$ weight
$(j-\abs\beta)_+$. Each monomial of a nonzero output at
$z^\alpha$ in degree $d_i$ has weight at least
$(d_i j-\abs\alpha)_+$ because the contributing indices sum
to $\alpha$. In particular for the product $G$ of all scalar
equations every monomial has weight at least
\[
 \sum_i\sum_{\alpha}(d_i j-\abs\alpha)_+
    =\sum_i\binom{d_i j+r-1}{r}.
\]
For each row the sum counts the monomials of total degree below
$d_i j$ in one additional variable. The box defining $A$ omits
none of the indices that contribute.

Since Frobenius is finite, $F$-purity gives a splitting for one
at level one \cite{Fed,MP}. By Lemma~\ref{lem:fedder} there is a
monomial of $G^{p-1}$ outside $\nn^{[p]}$. Its weight is at most
$p-1$ times the sum of all variable weights, giving
\[
       \sum_i\binom{d_i j+r-1}{r}
         \le n\binom{j+r-1}{r}.
\]
Comparison of leading coefficients along the assumed unbounded
sequence yields $N\le n$.
\end{proof}

Thus in positive characteristic the conjunction of the
regular-sequence and $F$-purity requirements has the same sharp
threshold as strong $F$-regularity with the regular-sequence
requirement, for very general forms and all the indicated tests.

\subsection{Convex weights and the exact finite bound}

More generally, with the notation of Theorem~\ref{th:mixed} put
\[
  \mathcal D_e(\rho)
    = n\sum_{j\ge e}h_A(j)\rho(j)-
       \sum_i\sum_{j\ge d_i e}h_A(j)\rho_{d_i}(j).
\]
For a vector of input exponents $\eta$ write $w_\rho(\eta)$
for its monomial weight, assigning $\rho(j)$ to level $j$.
The following form of the calculation contains more information
than the two coordinate bounds.

\begin{proposition}\label{prop:weight}
Under the assumptions of Theorem~\ref{th:splittings} let
$\mathcal M_q$ denote the set of exponent vectors $\eta$ for
which $x^\eta$ admits a splitting at the origin at level $\nu$.
In a suitable fixed adapted basis, simultaneously for every
allowed $\rho$ and every $q=p^\nu$,
\begin{equation}\label{eq:maxweight}
   \max_{\eta\in\mathcal M_q} w_\rho(\eta)
            =(q-1)\mathcal D_e(\rho).
\end{equation}
In fact a single monomial $B^{q-1}$ attains all these maxima for
each $q$.
\end{proposition}

\begin{proof}
A factor drawn from level $j$ of a degree-$d$ output has input
levels of sum at most $j$. By monotonicity and convexity their
weight is at least $\rho_d(j)$. The total weight of any monomial
surviving modulo $\nn^{[q]}$ is bounded by $q-1$ times the sum
of the variable weights. Applying Lemma~\ref{lem:fedder} proves
the upper bound.

For the chosen monomial $B$, in the monomial split model every
selected output uses the balanced list of levels. Its weight
is exactly the minimum $\rho_d(j)$ for every $\rho$. Hence
$B$ has weight $\mathcal D_e(\rho)$. Lemma~\ref{lem:survival}
transfers precisely this monomial to the generic coefficient
system and to the adapted basis of an arbitrary test, preserving
the level of each variable. Iteration gives the result for
$B^{q-1}$.
\end{proof}

\begin{remark}
For $H$ larger than all the specified orders and for $M_i=H$,
subtracting $C_e H$ from \eqref{eq:cost} gives exactly
$\mathcal D_e(\rho)$. Thus the characteristic-zero dimension
calculation for arbitrary convex profiles and the normalized
Frobenius maximum agree numerically. The two ideals of
Theorem~\ref{th:centres} use only the constant profile and the
jump at the first level. For general profiles \eqref{eq:maxweight}
is a support-function assertion on the indicated cone of weights.
It does not classify splittings for every individual monomial.
\end{remark}

\section{Arithmetic specialization}\label{sec:arithmetic}

We return to characteristic zero. For many applications a tuple
over a countable field is preferable to a geometric generic
point. An explicit congruence suffices for all the length tests
in this paper. It is important that the congruence can be imposed
at just one place.

\begin{theorem}\label{th:arithmetic}
Let $K$ be a field of characteristic zero equipped with a
nontrivial discrete valuation, and suppose $n\ge N$. Let
$f$ have coefficients in its valuation ring. Suppose its
projective zero scheme over $\overline K$ is smooth of the
prescribed codimension and its coefficientwise reduction is
$f^\circ$. Then the positive assertions of
Theorems~\ref{th:main}, \ref{th:centres}\textup{(i)},
\ref{th:mixed} and~\ref{th:reduced} hold over $\overline K$
and after algebraically closed extensions. There is no restriction
on the residue characteristic.

In particular tuples of rational forms with all these properties
are dense in the product of the coefficient spaces over any
finite set of completions of $\QQ$.
\end{theorem}

\begin{proof}
For each monomial test algebra the basis and its multiplication
table are defined over $\ZZ$. Every input and output subspace
from the order and convex constraints is a coordinate subspace
in this basis. The equations for a fixed test therefore make
sense over the valuation ring. Their projectivizations are
closed in projective space over the ring. Lemma~\ref{lem:compare}
transfers the dimension bounds from the geometric special fibre
to the geometric generic fibre, because the split witnesses
in Propositions~\ref{prop:special} and
Theorem~\ref{th:mixed} work in the residue characteristic.
For Theorem~\ref{th:reduced} use also the homogeneous rank-drop
locus from its proof. That dimension test holds in the special
fibre without any smoothness assumption on the split projective
variety.

The valuation and the reduced coefficients are the same in
every one of these applications. There is no intersection of
different congruence conditions on the lift. Lemma~\ref{lem:monomial}
over the algebraic closure now treats arbitrary test algebras.
The positive proof of Theorem~\ref{th:main} uses the assumed
smoothness on the generic fibre. The computation of discrepancies
then proceeds exactly as in Section~\ref{sec:discrepancy}.

For the density statement, start with arbitrary nonempty local
opens at the specified places. Choose a prime outside that set and
at that prime impose the nonempty open $f^\circ+p\ZZ_p^M$
in coefficient space of dimension $M$. Impose smoothness and
the correct codimension at one more new place. This is possible
because the open constructed in Section~\ref{sec:threshold} is
defined over $\QQ$ and has a rational point over each infinite
completion. For instance its complement is contained in the
zero locus of some nonzero polynomial, whose nonvanishing has
nonempty interior there. Weak approximation for affine space
\cite{Neu} now produces rational coefficients in all these opens.
Smoothness and codimension at a completion imply the corresponding
geometric assertions over $\QQ$ by field extension. The first
part proves all the jet conclusions.
\end{proof}

\subsection{Good lifts in one residue class}

Here is an alternative way of arranging actual algebraic examples.
For a prime $p$ let $M=\dim\mathcal P_n$ and use coordinates for
all monomials of all the forms. Consider integer tuples of the
shape $f^\circ+p v$, $v\in\ZZ^M$. These tuples are Zariski
dense in characteristic zero. Indeed any polynomial vanishing
on them becomes a polynomial vanishing on $\ZZ^M$ after an
invertible affine substitution over $\QQ$. Successively regarding
it as a one-variable polynomial shows that it is zero.
Consequently all the tuples of this shape in the smooth
projective open satisfy the theorem, and they are still Zariski
dense.

For a hypersurface one may arrange the second prime condition by
imposing diagonal reduction $\sum_j x_j^d$ at any other prime
not dividing $d$. Its gradient has no common projective zero
in that characteristic. The closed incidence of singular
projective points is proper over the coefficient space, so its
absence at the second prime suffices. The first prime can still
divide $d$. For a system of mixed degrees the preceding proof
does not require a smooth diagonal tuple.

\begin{example}\label{ex:arithmetic}
For $d=3$, $r=3$ and $n=27$ one can take nine separate products
of three variables modulo two and the sum of twenty-seven cubes
modulo five. For example let $g$ be this integral sum of products
and $h$ the sum of cubes. Every form
\[
                      5g+6h+10F,
\]
with $F$ an integral cubic, meets both conditions. For all the
resulting cones in characteristic zero, the smallest codimension
of the vertex fibre over tests of embedding dimension at most
three is $27-\binom{5}{3}=17$, attained already on the
degree-$<3$ total truncation. For the tests of embedding
dimension at most two the smallest discrepancy along that fibre
is also $17$. The equality of these two minima follows from
\eqref{eq:sumhilbert}.
\end{example}

\subsection{Why projective specialization suffices}

Some split tuples used above have large singular sets. Hence a
lifting argument that tried to transfer irreducibility of every
jet directly from the special fibre would impose an unnecessary
condition. Our transfer only uses heights of certain systems,
and in the lower parameter range the generic smoothness
of the restricted zero fibres. Irreducibility comes from the
smooth part of the original cone after lifting.

The same distinction is relevant to the quantifier on a family
of equations. For example if $g$ has the required good reduction
and $g+\lambda h$ is a pencil over a number field, the same
specialization works whenever the perturbation is integral and
vanishes modulo that prime, provided the new projective zero
scheme is smooth of the required codimension. Such values of
$\lambda$ may be infinite and Zariski dense without yielding a
proof for the complement of a finite set in the pencil.

\section{Uniform restriction for smooth systems}\label{sec:uniform}

In this section the characteristic is zero or greater than the
largest degree $D$. We first give a numerical dominance criterion
for the map of restriction to a variable linear subspace. Here
we require smoothness only of the common projective zero scheme.
Individual equations of the given tuple may be singular.

\subsection{The gradient estimate}

Let $V=k^n$ and $U=k^m$ with $1\le m\le n$. Suppose that
$f_1,\ldots,f_c$ define a smooth projective complete intersection
of codimension $c$ in $\PP(V)$. For $\delta$ among the degrees
and constants $\lambda_i$, not all zero in that degree, put
\[
    g=\sum_{i:d_i=\delta}\lambda_i f_i .
\]
Then
\begin{equation}\label{eq:critical}
       \dim\{v\in V\mid\nabla g(v)=0\}\ \le\ c-1 .
\end{equation}
Indeed the critical locus is a cone contained in $V(g)$ by
Euler's identity. Replace one defining equation by $g$ using an
invertible row change. A nonzero critical point on all the
remaining equations would be a singular point of the projective
complete intersection. Thus the remaining $c-1$ equations cut
the critical cone down to the origin, giving \eqref{eq:critical}.
This also shows that no nonzero row combination as above can be
the zero form.

Put
\[
 B_m=\sum_i \dim \Sym^{d_i-1} U^*
    =\sum_i\binom{m+d_i-2}{d_i-1}.
\]

\begin{theorem}[Simultaneous restriction]\label{th:restriction}
If $n\ge B_m+c-1$, the map
\begin{equation}\label{eq:restmap}
 \Hom(U,V)\longrightarrow\prod_i\Sym^{d_i}U^*,\qquad
                 T\longmapsto(f_i\circ T)_i
\end{equation}
has surjective differential at a general $T$ and is dominant.
More precisely, the locus where the $n$ tuples
\[
    \big((\partial_j f_i)\circ T\big)_{1\le i\le c},
             \qquad 1\le j\le n,
\]
fail to span $\bigoplus_i\Sym^{d_i-1}U^*$ has codimension at
least $n-c+2-B_m$.
\end{theorem}

\begin{proof}
Fix a nonzero functional on the direct sum, with components
$\lambda_i\in(\Sym^{d_i-1}U^*)^*$, viewed up to a common
scalar. Annihilating the indicated $n$ tuples means
\begin{equation}\label{eq:ann}
 \sum_i \lambda_i\big((\partial_j f_i)\circ T\big)=0
                         \qquad(1\le j\le n).
\end{equation}
Let $\delta$ be the largest $d_i$ with $\lambda_i\ne0$.
Choose a linear form $a\in U^*$ such that the list
$\lambda_i(a^{\delta-1})$ over $d_i=\delta$ is not all zero.
This is possible by polarization in our characteristic. More
explicitly the coefficients of $(\sum a_j z_j)^{\delta-1}$
are the distinct monomials of degree $\delta-1$ in the $a_j$
times nonzero multinomial constants. A nonzero functional gives
a nonzero polynomial.

Choose a complement to the subspace $V\otimes k a$ in $\Hom(U,V)$
and write $T=T'+v a$ for $T'$ in this complement, $v\in V$.
For each $T'$ the degree-$(\delta-1)$ parts of
\eqref{eq:ann} in $v$ are the components of $\nabla g(v)$, where
\[
     g=\sum_{d_i=\delta}\lambda_i(a^{\delta-1}) f_i .
\]
This computation uses only the terms with all $\delta-1$
arguments equal to $v a$. Terms from smaller degrees do not
contribute.

The solution set in $v$ has dimension at most $c-1$. Indeed its
projective closure in $\PP^n$ meets the hyperplane at infinity
inside the projectivization of the critical locus of $g$, of
dimension at most $c-2$ by \eqref{eq:critical}. A positive
dimensional affine component has a projective closure meeting
that hyperplane in dimension one less. This argument also treats
$c=1$, where the locus at infinity is empty. It allows equations
in \eqref{eq:ann} whose top homogeneous part vanishes.

The complement for $T'$ has dimension $nm-n$. Thus for each
functional the incidence fibre has dimension at most
$nm-n+c-1$. Adding $B_m-1$ for the projective parameter and
projecting to $T$ proves the codimension estimate. There is
no need for the form $a$ to depend algebraically on the
functional, since the dimension estimate holds on each fibre.

At a point of full span the differential sends a variation with
coordinate linear forms $l_j$ to the tuple
\[
        \left(\sum_{j=1}^n l_j\,(\partial_j f_i)\circ T\right)_i .
\]
The span gives every tuple in degree $d_i-1$ and multiplication
by linear forms spans each degree $d_i$. Hence the differential
is surjective. The source and target are affine spaces, so the
smoothness criterion gives dominance. Since the injective maps
form a dense open, their image is dense as well.
\end{proof}

\subsection{Passing a height test up a linear section}

Fix an input order, a test algebra and, if appropriate, a profile
$\rho$ and truncation orders. Denote the relevant input for one
coordinate by $E$ and the total scalar output dimension by $C$.
These are independent of the number $n$ of variables. For an
injective $T:k^m\hookrightarrow k^n$ the zero locus on $E^{\oplus m}$
of the pullback is the intersection of the zero locus on
$E^{\oplus n}$ with a linear subspace of codimension
$(n-m)\dim E$. If the pullback has height $C$, inequality
\eqref{eq:cut} yields
\[
 \dim V(f|_{E^{\oplus n}})
 \le m\dim E-C+(n-m)\dim E
 = n\dim E-C.
\]
This proves the full height. For the reduced zero-fibre test of
Theorem~\ref{th:reduced}, the ambient rank-drop locus intersected
with the linear subspace is contained in the rank-drop locus of
the restricted equations, since the restricted differential is
a composite with the linear inclusion. Applying the same argument
to the homogeneous rank-drop locus gives reducedness upstairs.
If $C=0$ this last assertion is immediate.

In positive characteristic the survival test transfers as well.
Choose coordinates of $V$ extending the given basis of $T(U)$.
The polynomial $G$ for the restricted map is obtained by setting
all variables with extra coordinate names to zero. If the
coefficient of \eqref{eq:nonzero} survives downstairs with a
given $B$, multiply $B$ by \emph{all} extra input variables to
obtain the upstairs monomial. In the coefficient in question
their exponents are then exhausted by this multiplier, so only
the restricted terms of $G$ can contribute. The same nonzero
coefficient is obtained. Each extra coordinate contributes $L_e$
total variables and $h_A(e)$ at the first level, precisely the
changes in $T_e,D_e$.

\begin{theorem}[Uniform range]\label{th:uniform}
Suppose $\operatorname{char} k=0$ or $\operatorname{char} k>D$.
If $n\ge B_N+c-1$, then every tuple defining a smooth projective
complete intersection of codimension $c$ satisfies the positive
assertions of Theorems~\ref{th:main}, \ref{th:centres},
\ref{th:mixed} and~\ref{th:reduced} in the indicated
characteristics.
\end{theorem}

\begin{proof}
Set $m=N$. For each fixed monomial test and finite list of the
required conditions, there is a nonempty open on the target
of \eqref{eq:restmap}. This includes the coefficient
nonvanishings of Lemma~\ref{lem:survival} when the ground field
has positive characteristic. Theorem~\ref{th:restriction}
supplies an injective $T$ meeting that open. The preceding
linear-section arguments give the corresponding tests upstairs.
For an arbitrary algebra, transfer the monomial tests using
Lemma~\ref{lem:monomial}. In the splitting argument the basis
of the original variable space can be chosen separately for
each monomial test, and kept fixed through the degeneration of
the algebra. The coordinate ideals appearing in the criterion
are intrinsic under this basis change. All the conclusions
now follow from their earlier proofs.

Importantly the tuple upstairs is fixed. Only $T$ varies with
the test. Thus this proof does not require the ground field to be
uncountable.
\end{proof}

\subsection{Quadrics in characteristic two}

\begin{corollary}\label{cor:quadric}
For every smooth projective quadric over $k$, the conclusions
of Theorem~\ref{th:uniform} hold when $n\ge2^r$, including in
characteristic two.
\end{corollary}

\begin{proof}
In characteristic different from two an algebraically closed
field gives a split nondegenerate restriction of even dimension
$2^r$. In characteristic two the polar form
$B(x,y)=f(x+y)-f(x)-f(y)$ is alternating. On its radical the
quadratic form is a square of a linear form, since $k$ is perfect.
If that radical has dimension at least two, it contains a nonzero
zero of $f$, a singular projective point. Consequently the
alternating form has rank at least $n-1$, and in even dimension
its rank is $n$. In either case it has a nondegenerate restriction
of dimension $2^r$.

On an even-dimensional subspace with nondegenerate polar form,
take a nonzero isotropic vector $v$ for the restricted quadratic
form, using algebraic closure. Choose $w$ with $B(v,w)=1$ and
replace $w$ by $w-f(w)v$ to make it isotropic. The plane gives
one product, and its orthogonal complement allows induction.
The resulting restriction is exactly \eqref{eq:special}. Use
the split tests directly and the preceding transfer arguments.
\end{proof}

\section{Diagonal forms and sums of powers}\label{sec:diagonal}

There is another way to obtain simultaneous results for special
equations. Here we work in characteristic zero. A diagonal form
of degree $d$ in $n$ variables will mean a sum of $n$ pure
$d$th powers of independent linear forms, equivalently a diagonal
polynomial with all coefficients nonzero over our algebraically
closed field. Sums of powers can approximate the required
products with far fewer variables than the general restriction
bound. We give the argument because the order and contact
conditions require some care when a product has repeated factors.

\subsection{A variable count from the cyclic arrangement}

Fix a single degree $d$ and $r\ge2$. In the construction of
Section~\ref{sec:cyclic}, group the $d$ positions for a fixed
$s$ according to equality of the vectors $\epsilon_{s,j}$.
Suppose there are $b_s$ groups of positive sizes
\[
 m_1,\ldots,m_{b_s},\qquad \sum_i m_i=d .
\]
Let $M_s=\max_i m_i$ and pick an index $a$ attaining that maximum.
Set
\begin{equation}\label{eq:diagcount}
 B_s'=\min\left(2^{d-1},\
            M_s\prod_{i\ne a}(m_i+1)\right),\qquad
 B'=\sum_{s\in\{0,\ldots,d-1\}^{r-1}}B_s'.
\end{equation}
The counts refer to positions in the cyclic arrangement, so they
are determined by the degree and the residue vector alone.

\begin{theorem}\label{th:diagonal}
A degree-$d$ hypersurface smooth away from the origin satisfies
the positive assertions of Theorems~\ref{th:main},
\ref{th:centres}\textup{(i)} and~\ref{th:mixed} if its equation
restricts to a diagonal form on a subspace of dimension at least
$B'$. In particular this holds for all diagonal forms of dimension
at least $B'$. We have
\begin{equation}\label{eq:diagupper}
 d^r\le B'\le d+(d^{r-1}-1)2^{d-1}.
\end{equation}
For fixed $r$ there is also the polynomial upper bound
$B'\le d^r(d+1)^{r-1}$.
\end{theorem}

\begin{proof}[Proof of the count]
For $s=0$ there is a single group, giving $B_0'=d$. For each
$s$ we have $2^{d-1}\ge d$ and
\[
 M_s\prod_{i\ne a}(m_i+1)\ge
 M_s\left(1+\sum_{i\ne a}m_i\right)\ge d .
\]
This gives \eqref{eq:diagupper}. To see the polynomial bound,
each row assigns a cyclic interval starting immediately after
the previous interval. The vector of memberships can change only
at a boundary between successive intervals or at the start of
the cycle. There are at most $r$ distinct boundaries, counting
the beginning and end of the concatenation and the $r-2$ internal
cuts between the $r-1$ rows. The number of distinct membership
vectors on the cycle is at most $r$, including the empty
assignment case. Thus $b_s\le r$. Bound $M_s$ by $d$, each
remaining factor by $d+1$, and sum.
\end{proof}

\subsection{An auxiliary equation with grouped factors}

Independently for each $s$ choose the product of $d$ different
variables if the first expression in the minimum is used. For
the second expression choose instead
\begin{equation}\label{eq:grouped}
             H_s=\sum_{\nu=1}^{M_s}\prod_{i=1}^{b_s}Y_{i,\nu}^{m_i},
\end{equation}
with all names private to this block. Take the sum over $s$ as
the auxiliary equation on its space of variables $W'$. The
number of variables in a grouped block is $M_s b_s$, at most
$M_s\prod_{i\ne a}(m_i+1)$ since $2^{b_s-1}\ge b_s$.
It is also at least $d$. A split block uses $d$ variables.
Thus $d^r\le\dim W'\le B'$.

Give each variable in a grouped block the weight rule for the
common vector of its positions. In the identity of
Lemma~\ref{lem:separate} one can regard the $m_i$ copies of
$Y_{i,\nu}$ as separate until the equality case. All their
indices are forced to be identical at equality. Consequently
for a selected output $\alpha$ the grouped part of the minimum
weight expression is exactly \eqref{eq:grouped} on the selected
columns. Indeed the power of a single chosen column occurs
with coefficient one before extracting its $u$-coefficients.
Different $\alpha$ use disjoint variables by the same recovery of
$v$ from one column and its name.

For both the power restriction and the convex restriction all
summands of \eqref{eq:grouped} have the same minimum required
order $t_0=\sum_i m_i a_i$, where $a_i$ is the lower order of
the corresponding column. The cyclic balance identity still
applies, counting multiplicities. The next elementary estimate
handles the cancellations among these summands.

\begin{lemma}\label{lem:grouped}
Suppose independent columns $Y_{i,\nu}$ of lengths at least $h$
are required to have orders at least $a_i$ as above. On this
constrained space, requiring $H_s=0\bmod u^h$ has codimension
at least $(h-t_0)_+$.
\end{lemma}

\begin{proof}
If $t_0\ge h$ the result is automatic. Otherwise discard all
coefficients from order $h$ on. Stratify by orders $e_{i,\nu}$
between $a_i$ and $h$, using $h$ for the zero column. Let
\[
 t=\min\left(h,\ \min_\nu\sum_i m_i e_{i,\nu}\right).
\]
In each of the $M_s$ summands,
$\sum_i(e_{i,\nu}-a_i)\ge(t-t_0)/M_s$ since $m_i\le M_s$.
These conditions use disjoint coordinates across summands.
Thus the cost of the orders is at least $t-t_0$.

If $t<h$, fix a minimizing summand and a factor in it. Write
the factor as $u^{e_{i,\nu}}$ times a unit. Its first $h-t$
unit coefficients are available since $e_{i,\nu}\le t$.
Hold all other variables fixed. After division by $u^t$, the
constant equation for this unit has finitely many possible
nonzero roots, and at any such root the derivative is nonzero
because the characteristic is zero. Each successive coefficient
equation determines the next unit coefficient with that same
nonzero multiplier. No other summand contains the variable.
The fibre dimension bound gives a further cost at least $h-t$
on every nonempty stratum. For $t=h$ the preceding order
estimate already suffices.
\end{proof}

Applying the lemma in each selected output gives the full
height, since the sum of the bounds is the scalar output
dimension. Thus the auxiliary form passes all the dimension
tests of Propositions~\ref{prop:special} and
Theorem~\ref{th:mixed}. We will use no reducedness assertion
about that auxiliary form.

\subsection{Realizing the auxiliary form in a closure}

For a product of $d$ distinct variables the sign identity
\[
 X_1\cdots X_d=\frac{1}{2^{d-1}d!}
   \sum_{\epsilon_2,\ldots,\epsilon_d=\pm1}
     \left(\prod_{i=2}^d\epsilon_i\right)
     \left(X_1+\sum_{i=2}^d\epsilon_i X_i\right)^d
\]
follows by expansion. This is the familiar squarefree case of
monomial Waring decomposition \cite{CCG,CCG2}. For a summand of
\eqref{eq:grouped} suppress $\nu$ and consider
\[
     \left(Y_a+\sum_{i\ne a} v_i Y_i\right)^d .
\]
Apply the forward difference of order $m_i$ and step $\tau$ in
each $v_i$ with $i\ne a$, evaluate at $v=0$, and divide by
$\tau^{d-M_s}$. The result is a polynomial in $\tau$ with
constant term
\[
                  \frac{d!}{M_s!}\prod_i Y_i^{m_i}.
\]
Indeed each exponent below $m_i$ in one of the varied parameters
is killed by differencing. At the lowest surviving total order
each exponent must equal $m_i$, and the differences supply
the factors $m_i!$. For $\tau\ne0$ the expression is a linear
combination of at most $\prod_{i\ne a}(m_i+1)$ pure powers.

\begin{proof}[Completion of the proof of Theorem~\ref{th:diagonal}]
Use the same parameter for every grouped term. Since scalar
coefficients can be absorbed into linear forms over $k$, the
auxiliary polynomial lies in the Zariski closure of pullbacks
of the diagonal polynomial in $B'$ variables by linear maps
from $W'$. Zero linear forms allow extra unused terms.

For any one dimension test the open locus on the space of forms
on $W'$ contains the auxiliary form. Its inverse image on the
space of linear maps is nonempty, by the closure statement.
It meets the dense open of injective maps since $\dim W'\le B'$.
The linear-section argument after Theorem~\ref{th:restriction}
then transfers the bound to the diagonal polynomial and if
necessary to the original polynomial. Repeat for every test.
The proof of Theorem~\ref{th:main} uses the smoothness of the
given hypersurface. With the mixed tests available,
Section~\ref{sec:discrepancy} gives the discrepancy conclusion.
\end{proof}

\begin{example}
For $r=2,d=4$, the four residues give group sizes
$(4),(1,3),(2,2),(3,1)$. Thus $B'=4+6+6+6=22$.
Using the squarefree expansion in every block would instead give
$32$. The sharp very general threshold is $16$. For $d=3$
and general $r$, the upper bound in \eqref{eq:diagupper} is
$4\cdot3^{r-1}-1$. At $r=2$ it is weaker than the sharp
nine-variable result for every smooth cubic in \cite{Cubic}.
\end{example}

\section{An exponential uniform bound in equal degrees}
\label{sec:cubes}

The restriction bound is useful for transferring all the conclusions
of the very general argument. For the irreducibility question
alone there is a much smaller uniform bound in equal degrees.
We now give an argument using the dependence between nearby
columns in the monomial algebra. It does not require a diagonal
restriction.

\begin{theorem}\label{th:cube}
Suppose $k$ has characteristic zero, all $d_i=d\ge2$, and the
projective complete intersection is smooth of codimension $c$.
If
\begin{equation}\label{eq:uniformcube}
                  n\ge 2^r c d^{r-1}(d-1)+c ,
\end{equation}
then $J_A(X)$ is an integral complete intersection of dimension
$(n-c)\ell(A)$ for every $A$ with $\edim A\le r$. In particular
all $(r-1)$-fold iterated jets have rational singularities.
\end{theorem}

At fixed $r$ the bound has the same order of growth in $d$ as the
necessary condition $n\ge c d^r$. The factor lost in the proof
comes from counting the number of neighbouring columns and the
number of times any one column participates in the argument. This
proof will only give a strict dimension inequality at the vertex.

\subsection{Keeping all balanced assignments}

It suffices by Lemma~\ref{lem:monomial} and the smooth-open
argument of Section~\ref{sec:threshold} to bound the vertex
dimension for monomial algebras strictly below $(n-c)L$.
Use $r-1$ variables $z$ and a last variable $u$, with heights
$h_v$ as before. Now write $x_v=x_v(u)$ for the vector of all
$n$ input columns at $v$.

Give every scalar variable in $x_v$ weight $\|v\|_2^2$. For
$\alpha=dv+s$ the lowest possible weight is attained precisely
by the assignments of $d$ indices with each coordinate as equal
as possible. Indeed if two entries in one coordinate differ
by at least two then transferring one unit decreases the
sum of squares. The balanced assignments all use indices at most
$\alpha$ and hence have sufficient height. After the weight
substitution, divide each equation by the power of the parameter
corresponding to this lower bound. It is harmless if a coefficient
of a particular $f_i$ is absent. At zero the equations become
\begin{equation}\label{eq:cubeequation}
   [Z^s] f_i\left(\sum_{\epsilon\in\{0,1\}^{r-1}}
                Z^\epsilon x_{v+\epsilon}\right)
              =0\pmod {u^{h_{dv+s}}}.
\end{equation}
Here $Z$ is a tuple of $r-1$ formal variables. We omit all
outputs with zero height and put missing inputs equal to zero.
Indeed the powers of $Z$ select exactly those assignments in
which the $j$th coordinate exceeds its smaller allowed value on
$s_j$ factors. Impose also the linear condition $x_0(0)=0$.
Lemma~\ref{lem:compare} permits us to work with this special
system.

Use the abbreviations
\[
                 B_0=c d^{r-1},\qquad
                 K=2^{r-1},\qquad p_0=d-1 .
\]
Each group of equations for a given $v$ has at most $B_0$
output columns and involves at most $K$ indices of input
columns. The bound \eqref{eq:uniformcube} says
$n-c+1>2K B_0 p_0$.

\subsection{Conditional dimensions}

Choose the generic point of any irreducible component of the
special vertex locus. Its coordinates are elements of its
function field $F$. Order the indices $v$ of positive height
by decreasing total degree, breaking ties arbitrarily. Write
$F_v$ for the field generated over $k$ by all coordinates at
earlier indices. For a positive integer $b$ write
$x_v^{<b}$ for the coefficients of $x_v$ below degree $b$.
Define
\[
 C_v(b)=n\min(b,h_v)-
          \operatorname{trdeg}_{F_v} F_v(x_v^{<b}),
 \qquad C_v=C_v(h_v).
\]
Additivity of transcendence degree in towers gives
$\sum_v C_v$ equal to the codimension of our component in the
space of all inputs. These numbers include any loss from
$x_0(0)=0$.

At step $v$ the other variables in \eqref{eq:cubeequation}
are in $F_v$, because $v+\epsilon$ comes earlier for
$\epsilon\ne0$. Put
\[
 M_v=c\sum_s h_{dv+s}.
\]
The sum over all $v$ of $M_v$ is $cL$. In fact every nonzero
output has a unique quotient and residue and that quotient has
positive height. The derivative of the group of equations with
respect to the $n h_v$ coefficients of $x_v$ is the
$F[u]$-linear map
\[
 (F[u]/u^{h_v})^{\oplus n}
 \longrightarrow
 \bigoplus_{i,s} F[u]/u^{h_{dv+s}},
\]
whose rows are the coefficients of $Z^s$ in $\nabla f_i$ of
the same vector polynomial. This follows by varying the
$Z^0$ column. Let $\ell_v$ denote the dimension over $F$ of the
cokernel and set
\[
                  E_v=C_v-M_v+\ell_v.
\]

\begin{lemma}\label{lem:truncation}
For every index of positive height $E_v\ge0$, and
\begin{equation}\label{eq:trunc}
                    C_v(b)\le E_v+B_0 b
                    \qquad(b\ge1).
\end{equation}
\end{lemma}

\begin{proof}
The dimension of the locus over $F_v$ of the new coefficients
is at most the dimension of the kernel of the displayed
derivative. For example take K\"ahler differentials of the
equations over $F_v$. In characteristic zero the dimension of
the span of the differentials of a tuple equals its transcendence
degree over the base, and the row rank supplies independent
relations. Thus $C_v\ge M_v-\ell_v$.

To bound $C_v(b)$, fix the coefficients below $b$ as well.
The derivative on the remaining coefficients has image $u^b$
times the previous image. The kernel of multiplication by
$u^b$ on the entire output space has dimension at most $B_0 b$,
since each cyclic summand contributes at most $b$. Hence the
restricted derivative has rank at least $M_v-\ell_v-B_0 b$.
The loss on the remaining coefficients is $C_v-C_v(b)$ by
additivity. Applying the same rank argument over the enlarged
field proves \eqref{eq:trunc}.
\end{proof}

\subsection{A relation between derivative rows}

Suppose $\ell_v>0$. Dualize the output of length $h$ by the
space of Laurent polynomials with powers $-h,\ldots,-1$, the
pairing being the coefficient of $u^{-1}$ of the product.
Let $b$ be the largest pole order appearing in an element of
the dual cokernel. We have $1\le b\le h_v$ and $\ell_v\le B_0 b$.
Take a generic element of that vector space over $F$, adjoining
$\ell_v$ independent parameters. It has pole order $b$.
Multiplication by $u^b$ gives polynomials $\lambda_{i,s}$ of
degree below $b$, with at least one nonzero constant term and
each divisible by $u^{(b-h_{dv+s})_+}$. We use $\lambda_{i,s}=0$
for a missing output.

The annihilation of all variations of $x_v$ says
\begin{equation}\label{eq:dual}
 \sum_{i,s}\lambda_{i,s}[Z^s]\nabla f_i
 \left(\sum_\epsilon Z^\epsilon x_{v+\epsilon}\right)
                       =0\pmod {u^b}.
\end{equation}
Indeed testing the $u^j$ variations for $0\le j<h_v$ recovers
every negative coefficient before multiplication by $u^b$.
Only coefficients below $b$ at the neighbouring indices enter.
If a column has height below $b$, it may be padded arbitrarily
to length $b$ without affecting \eqref{eq:dual}. To check this,
a contributing $\epsilon$ must satisfy $\epsilon\le s$, hence
$v+\epsilon\le dv+s$. Its height is at least $h_{dv+s}$,
and the multiplier supplies the remaining divisibility. A
missing column cannot contribute to a row of positive height.

\begin{lemma}\label{lem:fixedmult}
For fixed multipliers as above the relation \eqref{eq:dual}
has codimension at least
\begin{equation}\label{eq:multcodim}
                      (n-c+1)\lceil b/p_0\rceil
\end{equation}
on the independent truncated columns of this cube. The assertion
holds over an algebraic closure of the field of the multipliers.
\end{lemma}

\begin{proof}
By the padding observation we may include all $K$ columns,
each of length $b$. Restrict linearly to
$x_{v+\epsilon}=a^\epsilon y(u)$ for a fixed
$a\in k^{r-1}$, or in the algebraically closed extension.
The polynomial in the argument of the gradients becomes
$y(u)\prod_j(1+a_j Z_j)$. Since the gradient degree is $p_0$,
the coefficient combination of the gradients at multiplier
order zero becomes the gradient of
\[
 g=\sum_i\left(
 \sum_s\lambda_{i,s}(0)a^s
                  \prod_{j=1}^{r-1}\binom{p_0}{s_j}\right) f_i .
\]
Some coefficient in parentheses is a nonzero polynomial in $a$,
since all $s_j\le p_0$. Choose $a$ making the list nonzero.
The bound \eqref{eq:critical} applies to this $g$. There is
therefore a linear subspace of dimension $n-c+1$ which meets
its critical cone only at zero. This follows by taking $c-1$
general hyperplane cuts of the projectivized critical locus.
Restrict each coefficient of $y$ to that subspace.

If the first nonzero coefficient of $y$ occurs at $j$ with
$p_0 j<b$, then the left side of \eqref{eq:dual} at degree
$p_0 j$ is the nonzero gradient of $g$ there. Multipliers of
higher order have no contribution at that degree. This
contradicts the relation. Hence the first $\lceil b/p_0\rceil$
coefficients of $y$ must vanish. The system with fixed
multipliers is homogeneous in the input columns because the
degrees are equal. Inequality~\eqref{eq:cut} transfers this
codimension on the linear slice to the whole space.
\end{proof}

\subsection{Summing over intersecting cubes}

Let $Q_v$ be the set of indices of positive height of the form
$v+\epsilon$ in this cube. The joint codimension of
$(x_w^{<b})_{w\in Q_v}$ over $k$, meaning the number of scalar
coordinates minus their transcendence degree, is at most
$\sum_{w\in Q_v} C_w(b)$. Indeed in the induced order on the
subset one conditions only on earlier truncated columns in the
subset. Conditioning instead on all earlier full columns can
only decrease the transcendence degree of each new tuple.

On the other hand the coefficients of the generic multiplier
contribute $\ell_v$ transcendence degrees over the entire field
$F$, hence at least $\ell_v$ over these truncated columns. If
the multiplier is specified first, there are at most $B_0 b$
scalar parameters for it. Lemma~\ref{lem:fixedmult} bounds the
conditional transcendence degree of the truncated columns over
its field by their number of coordinates minus
\eqref{eq:multcodim}. Comparing the two orders of taking
transcendence degrees yields
\[
 \sum_{w\in Q_v}C_w(b)\ge
     (n-c+1)\lceil b/p_0\rceil-B_0 b+\ell_v .
\]
By \eqref{eq:trunc} and $\#Q_v\le K$,
\begin{align*}
 \sum_{w\in Q_v} E_w
 &\ge (n-c+1)\lceil b/p_0\rceil-(1+K)B_0 b+\ell_v\\
 &> (K-1) B_0 b+\ell_v
 \ \ge K\ell_v .
\end{align*}
The strict inequality uses \eqref{eq:uniformcube} and the last
one uses $\ell_v\le B_0 b$.

\begin{proof}[Completion of the proof of Theorem~\ref{th:cube}]
Every index $w$ occurs in at most $K$ of the cubes, since $v$
is determined by $w$ and $\epsilon$. There is at least one
positive defect $\ell_v$, because at $v=0$ the constant row of
the derivative of the output at $s=0$ vanishes on $x_0(0)=0$.
Summing the last strict inequality for all positive defects and
using $E_w\ge0$ gives
\[
          K\sum_w E_w > K\sum_v\ell_v.
\]
Consequently the codimension of the component is
\[
         \sum_v C_v=\sum_v(M_v-\ell_v+E_v)>cL .
\]
This applies to every component. The required vertex bound follows
by specialization. The smooth open, height and reducedness
arguments from Section~\ref{sec:threshold} give integral complete
intersections. One more ordinary iteration of any $(r-1)$-fold
jet is covered, so \cite{canonical} gives rational singularities.
\end{proof}

The defect estimate used homogeneity for the system in
\eqref{eq:dual} after fixing a multiplier. For different original
degrees that homogeneity need not hold. This explains the
equal-degree assumption in Theorem~\ref{th:cube} despite the mixed
scope of the restriction argument.

\section{Perturbations of the tangent equations}\label{sec:perturb}

The order calculations also give a result for nonhomogeneous
equations at an isolated singularity. There is a difficulty with
a naive degeneration to lowest degree. The vertex fibre for the
perturbed equations on an arbitrary ungraded test algebra does
not visibly carry a contracting action, so a local calculation at
the zero tuple might miss other components. Positive weights on
the constrained input give a global calculation.

\subsection{Highest forms for a positive filtration}

We use the following elementary form of the filtered regular
sequence argument \cite{Eis,Stu}. Give the variables of a
polynomial ring $S$ positive integral weights, filtering by
weighted degree at most $j$. Denote the highest weighted part
of a nonzero polynomial $h$ by $\operatorname{top}(h)$.

\begin{lemma}\label{lem:highest}
If the highest parts of $g_1,\ldots,g_m$ form a regular sequence,
the associated graded ring of $S/(g_i)_i$ is the quotient of $S$
by these highest parts. In particular the original equations are
a regular sequence and the two zero fibres have the same
dimension. If the highest-part quotient is reduced then so is
the original one.
\end{lemma}

\begin{proof}
Induct through the list. In the quotient by the preceding
equations, multiplication by the next equation preserves leading
classes up to multiplication by its highest part. This follows
because its highest part is a nonzerodivisor in the preceding
graded quotient. Hence multiplication is injective and every
nonzero element of the principal ideal it generates has leading
class divisible by that highest part. Passing to the next quotient
gives precisely the asserted graded ring. A nilpotent would
yield a nilpotent leading class. For the dimension equality one
may count the dimensions of pieces of filtration degree at most
$j$. They agree on the two sides, and their polynomial growth
exponent equals Krull dimension. Indeed the positive weighted
filtration is bounded on both sides by the ordinary degree
filtration with the index rescaled by fixed positive constants,
so the usual Hilbert polynomial growth gives the exponent.
\end{proof}

\begin{theorem}\label{th:perturb}
Let $n\ge N$ and suppose $f$ satisfies
Theorem~\ref{th:main}\textup{(iii)} and
Theorem~\ref{th:mixed} for all the indicated tests. Write
\[
              F_i=f_i+\sum_{a>d_i} f_{i,a},
\]
where the sums are finite and $f_{i,a}$ is homogeneous of degree
$a$. Assume $X'=V(F_i)_i\subset\A^n$ is an integral complete
intersection of codimension $c$ smooth away from $0$.
Then for every $A$ with $\edim A\le r$, $J_A(X')$ is an integral
complete intersection of dimension $(n-c)L$, with singular locus
the vertex fibre as a set. Its vertex codimension is
\eqref{eq:vertex}. For each $e\ge1$ the jets in
$(\mm_A^e)^{\oplus n}$ form a complete intersection of dimension
\eqref{eq:power}.

If the characteristic is zero and $\edim A\le r-1$, all the
conclusions of Theorem~\ref{th:centres}\textup{(i)} hold for
$J_A(X')$ with the corresponding two ideals.
\end{theorem}

\begin{proof}
Use a basis of $A$ adapted to the powers of $\mm_A$. For
inputs in $\mm_A^e$ with $e\ge1$, give each scalar variable of
level $j$ weight $2j-1$. In the output of $F_i$ at level $v$
a monomial from a degree-$a$ summand has weight at most
$2v-a$, because its input levels sum to at most $v$. Equality
requires that their sum be $v$, exactly the products contributing
to level $v$ in the associated graded algebra
\[
              \gr_{\mm_A} A=\bigoplus_j\mm_A^j/\mm_A^{j+1}.
\]
Thus the terms of weight $2v-d_i$ are precisely the scalar
equation for $f_i$ over that graded algebra. Its length, Hilbert
function and embedding dimension are unchanged. The output
coordinates range over $v\ge d_i e$ with their multiplicities
$h_A(v)$. The equations at the indicated weights form a regular
sequence by hypothesis, in particular none of them is the zero
polynomial. Lemma~\ref{lem:highest} proves the dimension and
complete intersection claims for $e\ge1$.

For the full jets use the result at $e=1$. It excludes all
components supported over zero by the strict dimension gap.
The affine-bundle calculation over the smooth part of $X'$
uses only the rank of its Jacobian and therefore still applies.
The $cL$ equations have the expected height and the scheme is
generically smooth with just one component. The argument about
the singular locus also remains valid because all $F_i$ vanish
to order at least two.

For the last assertion we need only the cylinders
\eqref{eq:cylinder} for $e=0$ with $a+b\ge1$. In their constrained
input every scalar coefficient with level $j$ in $A$ and power
$u^l$ has $j+l\ge1$, since the residue has positive $u$-order.
Give it the positive weight
\[
                         2(j+l)-1 .
\]
At output level $v$ and coefficient $u^w$ the terms of weight
$2(v+w)-d_i$ are again precisely the coefficient equations of
$f_i$ on the associated graded algebra. Higher-degree summands
have strictly lower weight. No new output positions occur since
the input space is the ideal $U_\rho(H)$ and its higher powers
are contained in the powers already taken in
Lemma~\ref{lem:output}. On those output coordinates that are
imposed, the top equations are a regular sequence by
Theorem~\ref{th:mixed} applied to the graded algebra and
Lemma~\ref{lem:height}. Equivalently the map of that theorem
is flat and one pulls back the coordinates of its target.
Lemma~\ref{lem:highest} proves the identical cylinder costs.

The proof of Proposition~\ref{prop:ambient} at $e=0$ only uses
such cylinders. Normality follows as before from the vertex
codimension. Inversion of adjunction gives the same discrepancies
and log canonical region. Applying the first assertion to one
more ordinary jet proves rationality as in
Section~\ref{sec:discrepancy}.
\end{proof}

The hypotheses on the global zero scheme allow us to state the
conclusion on the whole generalized jet scheme. The weighted
calculation of the constrained fibres and arc cylinders itself
uses only the lowest homogeneous parts of the equations and the
indicated restrictions on the centre.

\section{Consequences and scope}\label{sec:end}

\subsection{Several tests for one threshold}

For fixed degrees and $r$, the number $N$ is simultaneously the
threshold for several conditions on a very general tuple in
$\mathcal P_n$. The following comparison specifies the full
quantifiers, including the role of complete intersection
hypotheses in singularity tests.

\begin{corollary}\label{cor:comparison}
Suppose $n>c$ and the tuple is very general. The following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
 \item $n\ge N$.
 \item All $r$-fold iterated jets of $X$ have pure dimension.
 \item All jets with $\edim A\le r$ are integral complete
 intersections of dimension $(n-c)\ell(A)$.
 \item For every $A$ with $\edim A\le r$ the full evaluation
 $A^{\oplus n}\to A^{\oplus c}$ is flat.
\end{enumerate}
In characteristic zero these are equivalent to every
$(r-1)$-fold iterated jet being an integral complete intersection
of expected dimension with rational singularities. In positive
characteristic they are equivalent to every $(r-1)$-fold
iterated jet being cut out by the full regular sequence and
$F$-pure at the zero tuple.
\end{corollary}

\begin{proof}
A very general projective system has a nonempty smooth locus by
the incidence calculation of Section~\ref{sec:threshold}, which
only requires $n>c$. Theorem~\ref{th:main} gives
(a)$\Rightarrow$(c)$\Rightarrow$(b)$\Rightarrow$(a) and
(a)$\Rightarrow$(d). Pulling back the target coordinates by a
flat map as in (d) gives a regular sequence because the zero
fibre is nonempty, so (d) implies (b). In characteristic zero the
extra implication from (a) follows from
Theorem~\ref{th:centres}. Conversely the irreducibility
criterion in \cite{canonical} gives (b). In positive
characteristic use Theorem~\ref{th:centres} for sufficiency and
Proposition~\ref{prop:Fnecessary} for necessity.
\end{proof}

\subsection{Exact minima over the test algebras}

For very general systems above the threshold the minimum of
$\codim W_A$ over $\edim A\le r$ is
\[
                  n-\sum_i\binom{d_i+r-1}{r}.
\]
It is achieved by the algebra on $r$ variables truncated in total
degree $D$, since the Hilbert function through degree $D-1$ is
unrestricted there. The minimum of the vertex minimal log
discrepancy over $\edim A\le r-1$ in characteristic zero is
the same integer, achieved by the analogous truncation on
$r-1$ variables. In positive characteristic the same minimum
holds for the normalized maximum exponent on the vertex ideal
admitting a splitting, at every level with denominator $q-1$.
Thus these extrema already occur at finite, explicitly specified
algebras. In contrast the proof of failure below the threshold
uses a sequence of growing truncations to detect the leading
term.

The full Hilbert function can matter even at equal length and
embedding dimension. For instance the two test algebras
\[
   k[z,u]/(z,u)^3,\qquad k[z,u]/(z^2,u^3)
\]
have length six and embedding dimension two, with respective
Hilbert functions $(1,2,3)$ and $(1,2,2,1)$. For a cubic the
values of $b_A(3)$ are six and five. At $r=3$, $n=27$, the
vertex codimensions are therefore $21$ and $22$. The corresponding
values of $P_A$ are ten and nine. The two discrepancies along
the vertex in characteristic zero are $17$ and $18$, although
the discrepancies at the zero tuple are both $144$.

\subsection{Questions}

The primary remaining problem in \cite[Question 5.10]{survey}
is the isolated hypersurface case at the sharp bound. The argument
selecting disjoint variables uses the freedom to vary the original
coefficients. The uniform equal-degree argument retains all
balanced assignments at once and pays for overlaps. An
improvement in its estimate of the codimension of a derivative
relation, especially one using several relations together,
could reduce the gap.

Even for the coefficient space of very general forms it would
be useful to know whether the height tests of all lengths follow
from finitely many of them. The explicit test algebras attaining
the extrema above do not imply such a result, because their
extremality was deduced under the simultaneous hypotheses.
The arithmetic construction gives a different way of selecting
actual coefficients at the sharp threshold.

Finally, the formulas for two centres suggest computing the
corresponding regions for longer flags of powers of $\mm_A$.
Our argument computes contact codimensions for nonincreasing
convex profiles. A jump at a later level, without restricting
the input first, can violate convexity. In that case a balanced
list of indices need not minimize the sum of the required orders.
The extension to such conditions remains a separate question.

\phantomsection

\end{document}